\documentclass[12pt,oneside]{article}
\usepackage[paperwidth=7.5in,paperheight=10in,textwidth=5.38in,textheight=7.85in,centering,headheight=16pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,microtype}
\usepackage[unicode,colorlinks=true,allcolors=black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={The arithmetic of projective symmetries of rational polytopes},pdfauthor={David Ganz}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}

\newcommand{\A}{\mathcal A}

\newcommand{\qp}{\mathbb Q_{>0}}
\newcommand{\rp}{\mathbb R_{>0}}
\newcommand{\del}{\delta}

\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\cone}{\operatorname{cone}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Span}{\operatorname{span}}
\newcommand{\verts}{\operatorname{vert}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doiurl}[1]{\href{https://doi.org/#1}{doi:#1}}

\newcommand{\G}{\Gamma}
\newcommand{\Aug}{\widehat H}
\newcommand{\emb}{\operatorname{Emb}}

\newcommand{\KG}{K_{\G}}

\title{\bfseries The arithmetic of projective symmetries of rational polytopes}
\author{David Ganz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We determine the least real field over which the projective vertex permutations of a rational polytope act affinely in one chart. When the homogenization cone is connected, the degree is the order of a finite group of determinant classes and is at most the dimension of the cone. The fields obtained are precisely those generated by finitely many positive real roots of positive rational numbers. For each field we determine the minimum dimension and minimum vertex count, attained simultaneously.

We also classify the face-lattice isomorphisms of polytopes of hereditary set families. Each has a unique unimodular affine realization. We represent induced graph embeddings by isomorphisms onto faces of binary two-level polytopes. A construction of linear size uses one marked point. A construction of quadratic size needs no mark, even for abstract face-lattice maps. Joining with a fixed arithmetic realization preserves the prescribed least field and separates its symmetries from the graph embeddings.
\end{abstract}

\section{Two questions about realizing permutations}\label{intro}

A projective map carrying a polytope onto itself permutes its vertices.
Suppose the polytope has rational vertices. Given one realizable
permutation, it is easy to choose a projective representative with rational
entries. Given all the permutations, one may want a single rational change
of chart in which each permutation is realized by an affine map. The
difference already occurs for the symmetry that reverses a pair of rays
by a rational matrix $B$ satisfying $B^2=2I$. On a configuration whose only
pointwise ray symmetries are positive scalars, a lift of this reversal of
order two must use $B/\sqrt{2}$. We will determine the precise arithmetic
obstruction in arbitrary dimension.

The second question is how much of a combinatorial map one can recover
from its action near a vertex. Consider the polytope of a hereditary
set family, with its characteristic vectors as vertices. The empty set
distinguishes a simple vertex. An isomorphism of face lattices can move
this vertex, even if the two families are identical. Nevertheless the
combinatorial map always has a unimodular affine realization, and we
can describe all possible changes of origin. An application gives
polytopes in which isomorphisms onto \emph{proper} faces can be read as
embeddings of graphs.

The common issue is the distinction between a permutation, the group of
its lifts, and a realization in a chosen chart. For example, the arithmetic
obstruction vanishes for all polytopes in the second question, although
such a polytope can admit infinitely many projectivities fixing its
vertices pointwise. Conversely the first question leads to connected
examples with a unique projectivity for each permutation and a least field
of arbitrarily high degree. We show at the end how to combine these two
behaviours without mixing the permutations.

\subsection{The field and its cost}

Work throughout in the affine span of each polytope. The \emph{rank}
of a nonempty polytope is one plus its dimension, the dimension of
the corresponding homogenization cone. A direct sum of cones corresponds
to a join of polytopes. We call a cone connected when it has no
nontrivial direct sum decomposition. A chart over a real field $F$ means
a section by $\ell=1$ for a linear form $\ell$ over $F$ strictly positive
on the nonzero cone. It suffices that each of the given permutations have
\emph{some} lift preserving the chart.

\begin{theorem}[Least field]\label{front:field}
Let $P$ be a rational polytope and let $\G$ be any subgroup of its
projective vertex permutation group. There is a real number field
$\KG(P)$ such that a chart as above exists over $F\subseteq\R$ precisely
when $\KG(P)\subseteq F$.

If the homogenization cone is connected of rank $d$, take any rational
cone lifts $B_g$ of the permutations. Then
\begin{equation}\label{introfield}
 \KG(P)=\Q\bigl(|\det B_g|^{1/d}:g\in\G\bigr).
\end{equation}
Its degree $h$ is at most $d$ and divides the cardinality of every
vertex orbit and every facet orbit. If $h=d$, the group is abelian
of order $d$ and acts freely on both vertices and facets.

For a general cone take the compositum of the fields for the actions
of component stabilizers on their components, one per orbit.
\end{theorem}

Write $K(P)$ for the field of the full projective permutation group.
A \emph{radical} in this paper is a positive real number with a positive
integer power in $\Q$. Thus $\sqrt[6]{12}$ is a radical. The definition
requires a rational power of the number itself and excludes a general
tower of nested roots. For a real field $K$ write
\[
 \A(K)=\{b\in K:b>0,\ b^j\in\Q
                  \text{ for some } j\ge1\}/\qp .
\]
We write a group of classes multiplicatively, except in descriptions
by valuations.

\begin{theorem}[Realization and minima]\label{front:cost}
The fields $K(P)$ are exactly the fields $K$ generated over $\Q$ by
finitely many radicals. For such a field, $|\A(K)|=[K:\Q]=h$.
For $h\ge3$, among connected cones the minimum rank and vertex count
are $h$ and $2h$. For $h=2$ they are $4$ and $6$.

For arbitrary cones and $K\ne\Q$, decompose $\A(K)$ as a direct product
of nontrivial cyclic groups of prime-power orders $m_i$. Write
\[
 b=\sum_i m_i,\qquad
 t=\#\{i:m_i=2\},\qquad u=\#\{i:m_i=3\}.
\]
Then
\begin{align}
 \min_{K(P)=K}(\dim P+1)&=b+
 \begin{cases}
 0 & t\text{ even},\\
 1 & t\text{ odd and }u>0,\\
 2 & t\text{ odd and }u=0,
 \end{cases} \label{introd}\\
 \min_{K(P)=K}|\verts P|&=2b+2(t\bmod 2). \label{introv}
\end{align}
In each version one polytope attains both minima. For the rational
field one point suffices.
\end{theorem}

An effect of the parity correction can be seen already for degree six.
A quadratic field requires four homogeneous coordinates on its own.
Adjoining an independent positive cube root can raise this cost by
only two. A single connected cone of rank six suffices for the
compositum. The flexibility is greater for multiquadratic fields.
The cost of realizing degree $2^a$ with independent square roots is
linear in $a$ once direct sums are allowed.

We also derive the exact maximum degree subject to simultaneous upper
bounds on the dimension and number of vertices. This permits a comparison
between the two optimization problems. At fixed degree, the abstract
group of radical classes matters. At fixed rank, blocks of sizes three
and four account for most of the extremizers.

\subsection{Combinatorial isomorphisms and faces}

For a hereditary family $\Delta$ of subsets of $I$ containing all
singletons and the empty set, put
\[
 P(\Delta)=\conv\{\chi_S:S\in\Delta\}\subseteq\R^I .
\]
Here hereditary means closed under passage to subsets. A polytope
is binary if its vertices are zero-one vectors. It is two-level if,
for the direction of each facet, the vertices lie in that facet's
hyperplane and one parallel hyperplane.

\begin{theorem}[Hereditary families]\label{front:her}
Every isomorphism between the face lattices of two polytopes
$P(\Delta)$ is induced by a unique unimodular affine map. The map is
a relabelling of the set family followed by a uniquely specified
product of commuting changes of origin. Each change involves one
coordinate and is characterized by minimal nonmembers of the target
family. If every element occurs in an allowed pair, every projective
isomorphism is already the unique affine map inducing its permutation.
\end{theorem}

For finite simple graphs $F,G$, an induced embedding is an injection
of vertex sets preserving both adjacency and nonadjacency. A map
of polytopes onto a face is considered in the affine spans of its
source and image. The empty graph will have a nonempty polytope.

\begin{theorem}[Induced embeddings]\label{front:graph}
There are two assignments of binary two-level polytopes of skeleton
diameter two to finite simple graphs. Write $n,m$ for the numbers of
vertices and edges of the graph.
\begin{enumerate}
\item With one distinguished point, rank $4n+23$ and $11n+2m+44$
vertices suffice. Induced embeddings correspond bijectively to
projective isomorphisms onto faces carrying the distinguished point
to the distinguished point.
\item Without any distinguished point, put $r=\binom n2-m$.
Rank $17+5n+5m+7r$ and $39+11n+11m+15r$ vertices suffice. Induced
embeddings correspond bijectively to face-lattice isomorphisms onto
faces of the target, where the image face is part of the data.
\end{enumerate}
In both cases the geometric maps are coordinate inclusions up to
permutation. Isometric, affine and projective maps give the same
correspondence. Composition agrees with composition of graph embeddings.
For the first assignment even an isomorphism of the unmarked skeletons
is induced by a unique graph isomorphism.
\end{theorem}

The two constructions use different ways to single out the origin.
In the first a positive average specifies a rigid face, which fixes
the origin. In the second a square in an auxiliary bipartite graph
forces a complete bipartite graph on two triples in an enlarged graph.
Two universal vertices of this graph then locate the origin. This
argument works for a face sitting anywhere in the target and does not
assume that the origin is in the image.

\subsection{Relation to earlier work}

Bremner, Dutour Sikiri\'c, Pasechnik, Rehn and Sch\"urmann
\cite[Theorems 4, 7 and 8]{BDPRS} distinguish linear, projective and combinatorial
symmetries. Their direct sum decomposition and use of normalized
representatives are particularly relevant here. Symmetry in conversion
between polyhedral descriptions is discussed in \cite{BDS}. The decision problem for rational projective
equivalence already includes graph isomorphism. Kaibel and Schwartz \cite{KS} compare polytope
isomorphism problems with graph isomorphism. The reverse reductions
for rational affine and projective equivalence are treated in
\cite{Ganz}. The section of \cite{Ganz} on geometric maps over a fixed
permutation proves simultaneous splitting over the reals and gives a
rational-ray example with a square-root obstruction. We include the
splitting argument needed here in component form. The questions here
are the \emph{least} field of a simultaneous splitting, its degree, and
the optimal size of a realization. The lower-bound construction in
\cite{Ganz} concerns isomorphisms of whole polytopes. Our graph
constructions also preserve maps to smaller faces.

The arithmetic ingredient in \eqref{introfield} is the independence
of roots in distinct rational classes. We use the result of Carr and
O'Sullivan \cite{Carr} and give its short proof for positive real
radicals. The sum $b$ in Theorem~\ref{front:cost} also occurs in
the minimum permutation degree of an abelian group \cite{BM}.
The extra costs in \eqref{introd} and \eqref{introv} come from
connected cones and the difference between rank and the number of
extreme rays. Prescribing a field and prescribing a group can impose
different conditions on realizations. For comparison, Friese and Ladisch
\cite{FL1,FL2} study affine symmetries arising from a single orbit.
Chirvasitu, Ladisch and Sober\'on \cite{CLS} study dimension restrictions
for prescribed polytopal symmetries.

Hereditary families give the binary anti-blocking polytopes. Related
constructions occur in geometric inequalities for anti-blocking bodies
\cite{ASS} and in the theory of poset polytopes
\cite{Stanley,CFS}. The special case of independent sets of a matroid
uses all independent sets. Reconstructibility for the convex hull of
the \emph{bases} is a separate question \cite{PS}. For two-level
polytopes, the normalized slack matrix already records the affine
model \cite{Bohn,Slack}. For size bounds and enumeration within this class see
\cite{ACF,FMP}. Projective equivalence of realizations in slack
coordinates is studied in \cite{GMTW}. Theorem~\ref{front:her} also applies to
hereditary families having more than two levels in a facet direction.

The group realization problem for graphs goes back to Frucht
\cite{Frucht}. For polytopes see Schulte and Williams \cite{SW}.
Our starting point for the last two constructions is Doignon's
binary polytope of a graph \cite{Doignon}. The low diameter and
the use of the skeleton to control extra symmetries are due to him.
Our use of special bipartite graphs makes it possible to recognize
all maps between different objects, including maps to faces, and to
work in the two-level class. It also relates the construction to
edge polytopes \cite{HMOS}. Onn \cite{Onn} encodes a subgraph
isomorphism question by optimization over a polytope. Here the maps themselves are geometric isomorphisms onto faces. We give the required incidence arguments
in detail.

\subsection{Plan of the proofs}

Sections~\ref{sec:cone}--\ref{sec:comp} determine the chart field.
Sections~\ref{sec:model}--\ref{sec:budget} give the constructions,
sharp bounds and examples. Sections~\ref{sec:her}--\ref{sec:toggle}
describe all maps of hereditary families. The graph constructions
occupy Sections~\ref{sec:binary}--\ref{sec:frame}.
Section~\ref{sec:combine} returns to arithmetic by separating the two
types of factors in a join.

\section{Rational lifts and invariant charts}\label{sec:cone}

\subsection{The cone convention}

Let $P$ be a nonempty polytope with vertices $v_1,\ldots,v_N$
in $\Q^{d-1}$ spanning the ambient affine space. Rational elimination
provides these coordinates also when the polytope was first presented
in larger dimension. Write
\[
 a_i=(1,v_i),\qquad
 C=\cone(a_1,\ldots,a_N)\subseteq V=\R^d .
\]
A cone lift is an invertible map $T$ of $V$ with $TC=C$. Equivalently,
for a permutation $\pi$ and real numbers $b_i>0$,
\begin{equation}\label{raymap}
 Ta_i=b_i a_{\pi(i)}\quad (1\le i\le N).
\end{equation}
Indeed the listed rays are exactly the extreme rays, and a map
satisfying these equations has spanning image. Denote the group of
permutations obtained by $\Pi(C)$. When using a subgroup $\G$,
a section over $F$ means a homomorphism $g\mapsto L_g$ into
$\GL_d(F)$ satisfying \eqref{raymap} for $\pi=g$.

A projectivity between polytopes of equal dimension is induced in
homogeneous coordinates by a real invertible linear map, with denominator
nonzero everywhere on the source polytope. The denominator has constant
sign on this convex set. Multiplying by $-1$ if needed and using the
vertex images, one obtains a positive cone map as in \eqref{raymap}.
Conversely a cone map gives a projectivity by dividing by the height
of the image. Positivity on the generators makes this well defined
on the entire polytope. Two invertible maps inducing the same projectivity
on a relatively open set differ by a scalar. One proof is that the
two by two minors expressing collinearity are polynomials in the
coordinates and thus vanish identically on the span. A linear map
preserving every line is scalar.

We use the same conventions for two cones $C,C'$ in different rational
spaces of the same dimension. A section of a pointed cone by a linear
form strictly positive away from zero has one vertex per extreme ray.
Its faces, including the empty face, correspond to the faces of the
cone, with the zero face corresponding to the empty one. To see this,
homogenize a supporting affine inequality on the section, and conversely
restrict a homogeneous supporting inequality to the section. In
particular the rank of a nonempty face is the linear dimension of the
span of its corresponding cone face. We use the standard facts on
faces and vertex figures as in \cite{Zie}.

\begin{lemma}[Individual lifts]\label{lem:rat}
Every realizable ray permutation between rational cones has a rational
positive lift. More generally, if additional linear equations over
$F\subseteq\R$ in the entries of $T$ and the $b_i$ admit a real solution
with all $b_i>0$, there is such a solution over $F$.
\end{lemma}
\begin{proof}
Solve the combined linear equations, treating all matrix entries and
all multipliers as variables. Elimination gives an affine parametrization
over $F$ of the real solutions. Strict positivity defines a nonempty
open set in the real parameter space. Since $\Q\subseteq F$, this
set contains an $F$-point. With no free variables the unique solution
is already over $F$. Invertibility follows from spanning.
\end{proof}

\subsection{Intrinsic components}

We recall the decomposition from \cite[Section 4]{BDPRS}. Its properties
over the rationals will allow us to transport group actions between
components without enlarging fields.

Choose a basis from the $a_i$. On the basis indices join two distinct
indices if the corresponding coordinates occur together with nonzero
coefficients in some $a_i$. For each connected component $J$ of this
graph let $V_J$ be the span of its basis vectors and $C_J$ the cone
of all listed generators in $V_J$. Then
\[
 V=\bigoplus_J V_J,\qquad C=\bigoplus_J C_J .
\]
Every generator belongs to exactly one summand since its support is
a clique. These are rational subspaces with rational projections.

\begin{lemma}\label{lem:component}
The kernel of the permutation action on rays is
\[
 D_C=\left\{\bigoplus_J s_J I_{V_J}:s_J>0\right\}.
\]
The partition of rays is independent of the basis. Every cone
isomorphism permutes the components, and each component is connected.
\end{lemma}

\begin{proof}
A map fixing all rays is diagonal in the chosen basis. Each generator
is an eigenvector, so the diagonal entries agree along its support.
Conversely these equalities suffice, and all the entries must be
positive. Two rays are now in the same component exactly when the
eigenvalues on them agree for every member of the kernel. This is
intrinsic and invariant under conjugating the kernel by any cone
isomorphism. A further decomposition of any component would allow
separate scalings of its parts, contradicting this characterization.
\end{proof}

\begin{example}
For a simplex every ray gives its own component, so all permutations
can be lifted by permuting the homogeneous vertex basis. For a
quadrilateral the four rays in rank three have one relation with
all coefficients nonzero. Thus the cone is connected. A diagonal
freedom of dimension four in the first example with four vertices
has fallen to dimension one for the quadrilateral. The difference
matters even though either configuration can be labelled with four
letters.
\end{example}

\subsection{Three forms of the same lifting problem}

A form over $F$ means a linear functional with coefficients in $F$
in the chosen rational coordinates. The following equivalence includes
an interior-point version, which will also yield a dimension estimate.

\begin{proposition}\label{prop:eq}
For a subgroup $\G\le\Pi(C)$ and $F\subseteq\R$ the following conditions
are equivalent.
\begin{enumerate}
\item There exists a section over $F$.
\item There is a form $\ell$ over $F$ positive on $C\setminus\{0\}$
such that each $g\in\G$ acts by an affine map on
$C\cap\{\ell=1\}$.
\item There is an interior vector $v\in F^d$ whose ray is preserved
by some lift of each $g\in\G$.
\end{enumerate}
In the last two assertions real maps are allowed. They can then be
chosen over $F$.
\end{proposition}

\begin{proof}
Given a section, average the height form $a\mapsto a_0$ by composing
it with the group elements. The resulting form has the required
positivity and coefficients. Likewise average $\sum_i a_i$. Its
strict positivity in every nonzero supporting inequality gives an
interior fixed vector.

Conversely, an affine automorphism of the section $\ell=1$ has a
unique linear extension preserving $\ell$. The extension sends
$a_i/\ell(a_i)$ to the corresponding normalized vector. These
vectors span $V$, and the two lists are over $F$. Thus each extension
is over $F$ and the extensions respect multiplication by uniqueness
on the spanning list.

Finally suppose that $v$ is as in the third assertion. For each
$g$ scale the chosen lift by a positive scalar so that it fixes $v$.
Any two such lifts differ by an element of $D_C$ fixing $v$. The
projection of an interior vector lies in the interior of each
nonzero component, so all these scalars equal one. Uniqueness gives
multiplication. The equations fixing $v$ are linear over $F$.
Lemma~\ref{lem:rat} and uniqueness give the field assertion.
\end{proof}

For clarity, the second assertion allows a different positive lift
from the one used to start the problem. For example, on a simplex
an arbitrary positive diagonal map fixes all vertex rays. It need
not preserve the given section. The identity permutation has only
the identity as an affine representative on the section.

\subsection{How sections can differ}

Once a field works, the following describes the residual choice of a
group of lifts. Put $D_C(F)=D_C\cap\GL_d(F)$. Since the component
basis is rational, its scalars are in $F$.

\begin{proposition}\label{prop:conj}
Two sections of $\G$ over $F$ differ by conjugation by an element
of $D_C(F)$. The conjugating element is unique up to a common
positive factor over $F$ on each orbit of components.
\end{proposition}

\begin{proof}
Let $L,M$ be the sections. There are positive numbers $a(g,J)$
in $F$ with
\[
 M_g|_{V_J}=a(g,J)L_g|_{V_J},\qquad
 a(gh,J)=a(g,hJ)a(h,J).
\]
On the stabilizer of $J$ this gives a homomorphism to the positive
scalars, trivial because the stabilizer is finite. In each orbit
choose a representative $J_0$ and maps $s_J\in\G$ with $s_JJ_0=J$.
Write $b_J=a(s_J,J_0)$. From $s_{gJ}^{-1}gs_J$ in the stabilizer
we get $a(g,J)=b_{gJ}/b_J$. Thus $M_g=D L_g D^{-1}$ with $D$ acting
by $b_J$ on $V_J$. The displayed ratios determine the scalars up to
one factor per orbit.
\end{proof}

This elementary form of the cocycle argument avoids taking arbitrary
roots of elements of $F$. It also gives a description of the possible
charts. For a chosen section $L$, form the positive part of its
invariant dual space. Apply all inverse component scalings to these
forms by precomposition. By Proposition~\ref{prop:conj} the result
is precisely the set of forms in Proposition~\ref{prop:eq}(2),
since any such form is fixed by the unique section it induces.

\section{Determinants and radical classes}\label{sec:det}

\subsection{Removing the scalar in a connected cone}

For the moment $C$ is connected and $d=\dim V$. Choose rational
positive lifts $B_g$ by Lemma~\ref{lem:rat}. Put
\begin{equation}\label{normal}
 r_g=|\det B_g|^{1/d},\qquad L_g=r_g^{-1}B_g,\qquad
 \del(g)=r_g\qp\in\rp/\qp .
\end{equation}
An element of the quotient is written as a multiplicative coset.
There is no choice of a complex root in this definition.

\begin{lemma}\label{lem:normal}
The map $\del$ is a well-defined homomorphism. The $L_g$ form the
unique real section, and the least field for a section is
$K=\Q(r_g:g\in\G)$.
\end{lemma}

\begin{proof}
Two rational lifts differ by a positive scalar by
Lemma~\ref{lem:component}. Comparing any nonzero entry in the two
matrices shows that this scalar is rational. If
$B_gB_h=c(g,h)B_{gh}$ then $c(g,h)>0$ is rational and
\[
 r_gr_h=c(g,h)r_{gh}.
\]
This proves the assertion about $\del$, and division gives
$L_gL_h=L_{gh}$. Any section consists of finite order elements. Their
absolute determinants are one. Among positive scalar multiples of
$B_g$ exactly one matrix has this property. Finally the normalized
matrices have entries in $K$, and if all entries are in $F$ then the
ratio of a nonzero entry of $B_g$ to that of $L_g$ puts $r_g$ in $F$.
\end{proof}

Changing rational coordinates conjugates these matrices. More generally,
a real projective equivalence to another rational polytope admits
a rational lift between the two cones inducing the same permutation,
by Lemma~\ref{lem:rat}. Conjugating by that lift preserves the classes
for corresponding subgroups. This observation will persist for
disconnected cones since the section property itself is invariant under
rational conjugation.

\subsection{Independence of radicals}

Here is a proof of the special case of the theorem on independence of
roots \cite{Carr} used in this paper. It is useful to distinguish two
sources of characters in the proof. Ratios in a cyclotomic field
can be irrational, so simply grouping by the action over the cyclotomic
field would not finish the argument.

\begin{lemma}\label{lem:indep}
Radicals $b_1,\ldots,b_s$ in distinct classes modulo $\qp$ are
linearly independent over $\Q$.
\end{lemma}

\begin{proof}
Choose $N$ with $b_i^N\in\Q$ for all $i$, let $M=\Q(\mu_N)$, and
let $E=M(b_1,\ldots,b_s)$. Here $\mu_N$ is the group of $N$th roots
of unity. The extension $E/M$ is Galois, and
$\sigma\mapsto\sigma(b_i)/b_i$ is a character of $\operatorname{Gal}(E/M)$
with values in $\mu_N$. In a rational linear relation, collect the
terms for each distinct character. Each resulting sum vanishes
separately. Indeed, apply each $\sigma$ to the relation, multiply
by the inverse value of the chosen character and average. The
average of a nontrivial character is zero by translation by an
element on which its value differs from one.

Within one character class divide by one $b_i$. The ratios $y_j$
obtained lie in $M$ and are real. Complex conjugation is central
in $\operatorname{Gal}(M/\Q)$, so every conjugate of such a ratio is real.
Since $y_j^N$ is rational, these conjugates are $y_j$ or $-y_j$.
Thus the ratios transform under sign characters of this second
Galois group. Two characters could agree only if the corresponding
ratio of ratios were rational, contrary to the distinctness hypothesis.
Averaging a second time gives the claimed independence.
\end{proof}

\begin{proposition}\label{prop:class}
Let $A$ be a finite subgroup of $\rp/\qp$. Every representative of
a class in $A$ is a radical. Choose one such $b_a$ for each $a\in A$,
with $b_1=1$. Then
\begin{equation}\label{classfield}
 K_A=\Q(b_a:a\in A)=\bigoplus_{a\in A}\Q b_a,\qquad
 \A(K_A)=A .
\end{equation}
Conversely every field generated by finitely many radicals is of
this form for the group generated by their classes.
\end{proposition}

\begin{proof}
The order of a class gives a rational power. The $b_a$ are
independent by Lemma~\ref{lem:indep}. The indicated span is closed
under products, since $b_a b_{a'}/b_{aa'}$ is rational. It contains
$1$, and multiplication by any nonzero element is injective, hence
surjective in finite dimension. The span is therefore a field.
A radical in the field with a new class would contradict
Lemma~\ref{lem:indep}. Conversely a finite list of torsion classes
generates a finite group since the quotient is abelian. Representatives
of all its elements are rational multiples of products of the original
numbers and their inverses.
\end{proof}

\begin{corollary}\label{cor:fieldops}
For finite groups $A,A'$ of classes one has
\[
 K_AK_{A'}=K_{AA'},\qquad K_A\cap K_{A'}=K_{A\cap A'}.
\]
For a connected cone and $A=\del(\G)$ the correspondence
$U\mapsto K_U$ identifies the subgroups of $A$ with the fields
arising from subgroups of $\G$. In particular
$[\KG(P):\Q]=|A|$.
\end{corollary}
\begin{proof}
Products of representatives give the compositum. Both fields have
bases cut from one basis indexed by $AA'$, so their intersection
has the common basis. For a subgroup $J\le\G$ apply
Lemma~\ref{lem:normal} and Proposition~\ref{prop:class} to $\del(J)$.
Every subgroup $U$ of $A$ is the image of $\del^{-1}(U)$.
\end{proof}

We have not used a claim about arbitrary intermediate fields of a
radical extension. The following version, which applies to any
specified real field, is enough for modifying the symmetry group.

\begin{corollary}\label{cor:index}
Let $C$ be connected and let $F\subseteq\R$. There is a largest
subgroup of $\G$ admitting a chart over $F$. It is normal and has
index $[A:A\cap\A(F)]$. In particular the smallest loss of symmetry,
measured by subgroup index, in insisting on a rational chart is the
degree of the least field.
\end{corollary}
\begin{proof}
Use the inverse image under $\del$ of $A\cap\A(F)$.
Representatives of a class differ by a positive rational, so
membership in $F$ is a property of the class. The subgroup criterion
is now precisely \eqref{introfield}.
\end{proof}

\subsection{Exponents and valuations}

All the quantities in the connected formula can be described
rationally once generators of $\G$ and rational lifts are known.
For a prime $\ell$ and a positive rational $q$, let $v_\ell(q)$
be its exponent in the prime factorization, allowing negative values.
Identify a radical class $[z]$ with
\begin{equation}\label{valvectors}
 \left(\frac{v_\ell(z^N)}{N}\bmod\Z\right)_{\ell}
 \ \in\ \bigoplus_{\ell\ \mathrm{prime}}\Q/\Z ,
 \qquad z^N\in\Q .
\end{equation}
Common multiples show independence of $N$. The kernel is trivial
on classes, since integral exponents give a rational value for
the positive root. Conversely a finite list of rational exponents
defines a product of prime powers, giving every vector. With
$z=r_g$ one can take $N=d$. Thus prime valuations of determinants
modulo $d$ on generators suffice for the calculation. This is a
description by finite operations. It makes no assumption on the
cost of integer factorization.

\begin{example}\label{ex:dependent}
Suppose the classes under consideration are those of
$\sqrt 6,\sqrt{10},\sqrt{15}$. In the coordinates for $2,3,5$
they give the vectors
\[
 \tfrac12(1,1,0),\quad \tfrac12(1,0,1),\quad \tfrac12(0,1,1)
 \pmod{\Z^3}.
\]
They generate a group of order four, and none by itself generates
the field. The subgroup associated to $\Q(\sqrt{15})$ has index
two. In contrast, the classes of $\sqrt{2}$ and $\sqrt[3]{3}$ have
coprime orders and their product generates a cyclic group of order
six. Both of these groups will occur as determinant images.
\end{example}

The exponent of $A$ divides $d$ by \eqref{normal}. The stronger
bound on its \emph{order} uses positivity. Divisibility by the order
should not be inferred from an exponent calculation.

\section{Rank and orbit bounds}\label{sec:rank}

\subsection{An interior vector bounds the degree}

Suppose $C$ is connected, $K=K_A$ and $h=|A|$. Choose a common
fixed interior vector $v$ for the normalized action, for example
the average of $\sum_i a_i$ under the $L_g$. Write
\[
 U(v)=\Span_{\Q}\{v_1,\ldots,v_d\}\subseteq\R
\]
using any fixed rational linear coordinates. This space is independent
of the rational basis used. For this paragraph the $v_j$ denote
coordinates of the vector $v$.

\begin{lemma}\label{lem:span}
For every nonzero fixed vector $v$, the space $U(v)$ is a nonzero
$K$-vector space. In particular $h\le d$.
\end{lemma}
\begin{proof}
The equation $B_gv=r_gv$ implies $r_gU(v)\subseteq U(v)$ since $B_g$
is rational. Products and rational linear combinations give all of
$K$ by Proposition~\ref{prop:class}. Thus
$\dim_{\Q} U(v)=h\dim_K U(v)$, and the left side is at most $d$.
\end{proof}

\begin{proposition}\label{prop:ext}
If $h=d$ then $\del:\G\to A$ is an isomorphism. In particular $\G$
acts as the regular group on every orbit of rays, and likewise on
every orbit of facets.
\end{proposition}
\begin{proof}
The coordinates of an interior fixed vector are now linearly independent
over $\Q$. For $g$ in the kernel, $L_g$ is rational and
$(L_g-I)v=0$, so all its rows agree with those of $I$. Therefore
$g=1$. If $g$ preserves a ray then it fixes a rational generator
pointwise since $L_g$ has finite order and the eigenvalue is positive.
Applying $B_g$ to this generator shows that $r_g$ is rational.
If $g$ preserves a facet, use a rational supporting normal for the
facet and $L_g^{-T}$. It preserves the positive normal ray and
$L_g^{-T}=r_g B_g^{-T}$. The same argument applies.
\end{proof}

There is a useful description of the action in the equality case.
Choose the fixed vector $v$ by averaging a rational vector, so all
its entries belong to $K$. They form a basis of $K$ over $\Q$.
Identify the rational row space with $K$ by $u\mapsto uv$.
Then
\[
 (uB_g)v=r_g(uv).
\]
Thus the row action of the chosen rational matrix is multiplication
by $r_g$ in that basis. A change of rational coordinates places the
row action in the monomial basis \eqref{classfield}. This describes
the matrices even if the polytope has more than two orbits of
vertices.

\subsection{All face ranks}

There is an orbit restriction for faces of every rank. The use of
a connected cone in the following statement concerns the whole
cone only. A face itself is allowed to be disconnected.

\begin{theorem}\label{thm:orbit}
Let $D$ be a nonzero face of $C$ of rank $j$, let $J$ be its setwise
stabilizer in $\G$, and let $a=|\del(J)|$. Then
\[
 a\le j,\qquad \exp(\del(J))\mid j,\qquad
 h/a\mid |\G D|.
\]
For a proper nonzero face we also have $a\le d-j$ and
$\exp(\del(J))\mid d-j$. In particular $h$ divides the size of
each orbit of rays and facets.
\end{theorem}

\begin{proof}
On the rational span $W$ of $D$, each $B_g$ for $g\in J$ restricts
to a rational map whose absolute determinant is $r_g^j$, since
the restriction of $L_g$ has finite order. The exponent therefore
divides $j$. Averaging a relative interior point of $D$ gives a
nonzero fixed vector in $W$. The proof of Lemma~\ref{lem:span}
in a rational basis of $W$ bounds the order by $j$ even if the
restricted action has a kernel.

When $D$ is proper, the dual face
\[
 D^\diamond=\{\ell\in C^*:\ell|_D=0\}
\]
has dimension $d-j$ and is stabilized by the same group in the
contragredient action. Indeed it contains a functional exposing
precisely $D$, positive on all other generating rays, and thus
contains a relatively open subset of the annihilator of $W$.
Its rational lifts $B_g^{-T}$ have normalizing scalars $1/r_g$.
The same proof gives both claims for $d-j$. Finally the image
of $J$ has index $h/a$ in the image of $\G$ and this index divides
$[\G:J]$.
\end{proof}

For instance, when $j$ is relatively prime to the exponent of
$A$, all orbits of faces of rank $j$ have size divisible by $h$.
An equivalent version for the total counts is the following.
If $f_{j-1}$ is the number of faces of dimension $j-1$ of $P$,
put $A[j]=\{a\in A:a^j=1\}$. Then
\begin{equation}
 [A:A[j]]\mid f_{j-1}.
\end{equation}
In fact $\del(J)\subseteq A[j]$ for every such face. Intersecting
these subgroups $A[j]$ gives the analogous bound for flags with
specified ranks, since a setwise stabilizer of a flag fixes every
member by rank. For example, including two relatively prime ranks
forces divisibility by $h$.

\subsection{The fixed space of the rational subgroup}

Let $H=\ker\del$. The rational subgroup $H$ is the largest subgroup
of $\G$ whose normalized action is over $\Q$. We can say exactly
how the invariant dimensions change on passing to $H$. For a subgroup
$J$, $V^J$ denotes its fixed space under the normalized action.

\begin{theorem}\label{thm:fixed}
As a real representation of $\G/H$, the space $V^H$ is a direct sum
of $\dim V^\G$ copies of the regular representation. In particular
\begin{equation}\label{fixed}
 \dim V^H=h\,\dim V^\G .
\end{equation}
More generally, for $H\le J\le\G$,
$\dim V^J=[\G:J]\dim V^\G$.
\end{theorem}

\begin{proof}
Write $W=V^H$. It has a rational basis because the equations
$(L_g-I)v=0$ for $g\in H$ have rational coefficients. It is invariant
under $\G$ by normality, hence also under all the rational matrices
$B_g$. On $W$ an element $gH$ of order $e>1$ has trace
\[
 \tr(L_g|_W)=\frac{\tr(B_g|_W)}{r_g}\in r_g^{-1}\Q .
\]
The trace also belongs to $\Q(\mu_e)$ since the action on $W$ has
order dividing $e$. If the trace is nonzero, $r_g$ lies in that
cyclotomic field. As in Lemma~\ref{lem:indep}, the real radical
$r_g$ then has conjugates among $\{\pm r_g\}$. Its square is rational.
But $e$ is the order of the class of $r_g$, hence $e=2$. The action
on $W$ is now an involution, with integral trace. Nonvanishing
would force $r_g$ itself to be rational, a contradiction.

Averaging over $\G/H$ projects $W$ onto $V^\G$ with trace
$\dim W/h$. This proves \eqref{fixed}, and the same averaging over
$J/H$ gives the more general formula. The complex character just
computed is $\dim V^\G$ times the regular character. Character theory
over $\mathbb C$ gives an isomorphism after complexification
\cite{Serre}. To descend it, the intertwining equations between the
two real representations are linear over $\R$. On their real
solution space the determinant is a polynomial which is nonzero
at some complex point of its complexification. It is therefore
nonzero at some real point.
\end{proof}

This identity applies verbatim to any subgroup in place of $\G$,
with its own kernel and image. It also holds for the dual action,
and for the span of an invariant face with the kernel defined in
the ambient group. In the last assertion the matrices on that
span are restrictions of $B_g/r_g$, which is all that the trace
calculation used.

\begin{corollary}
If $h>d/2$ then the common fixed space has dimension one.
There is exactly one invariant interior ray, and exactly one
invariant positive form up to scale.
\end{corollary}
\begin{proof}
Averaging gives at least one interior fixed vector and one positive
fixed form. Since $h\dim V^\G\le d$, the fixed space is one
dimensional. Use the dual identity for forms. An invariant positive
ray is fixed pointwise by every normalized lift since these lifts
have finite order.
\end{proof}

\begin{remark}
The equality $\dim V^H=h\dim V^\G$ concerns $V^H$ rather than all
of $V$. For instance one cannot use it to replace the exponent
in Theorem~\ref{thm:orbit} by the order merely by observing that
the determinant classes form a group. For a face the subgroup
acting trivially on these classes can still move vectors in its
span.
\end{remark}

\section{Direct sums, duality and compatibility}\label{sec:comp}

\subsection{Stabilizers determine the field}

We return to a cone $C$ with any number of components. For a subgroup
$\G\le\Pi(C)$, write $\G_J$ for the setwise stabilizer of $C_J$
and $\overline\G_J$ for its permutation image on the rays of that
component. An element of $\G_J$ may act nontrivially on other components while fixing all rays of $C_J$.
Take $J$ from one representative of each orbit on components.

\begin{theorem}\label{thm:sum}
The least field for $\G$ is
\[
 \KG(P)=\prod_J K_{\overline\G_J}(C_J),
\]
where the product denotes the compositum, and the notation for a
cone means the field of any rational positive section of that cone.
For the full symmetry group one can equivalently use the compositum
of the fields of all components with their full permutation groups.
\end{theorem}
\begin{proof}
Given a section over $F$, restrict it to the stabilizer and then
to $V_J$. An element of the stabilizer acting trivially on the
rays of $C_J$ acts on the component by a positive scalar of finite
order, hence by the identity. This gives a section of
$\overline\G_J$ over $F$ since $V_J$ has a rational basis.
Thus $F$ contains each of the indicated fields.

Conversely, work in one orbit with representative $J_0$. Write
$L$ for the normalized action of the stabilizer on $V_{J_0}$,
composed with its permutation quotient. For each component $J$
of this orbit choose $s_J$ carrying $J_0$ to $J$, with $s_{J_0}=1$.
Choose rational cone isomorphisms $R_J:V_{J_0}\to V_J$
inducing the indicated ray maps, with $R_{J_0}=I$. This is possible
by Lemma~\ref{lem:rat}. On $V_J$ use
\begin{equation}\label{trans}
 M_g|_{V_J}=R_{gJ}L(s_{gJ}^{-1}gs_J)R_J^{-1}.
\end{equation}
The argument of $L$ belongs to the stabilizer of $J_0$. Its
permutation transported along the outside maps equals $g$ on these
rays. In $M_gM_h$ the factors $R_{hJ}^{-1}$ and $R_{hJ}$ cancel.
The two arguments of $L$ multiply to $s_{ghJ}^{-1}ghs_J$.
Thus the maps on all orbits together form a section over the
compositum.

For the full group a symmetry of any component extends by identity
elsewhere. Components in the same orbit have equal fields by
rational transport.
\end{proof}

This completes Theorem~\ref{front:field}. The least field exists
as a subfield of $\R$, with its specified real embedding.

\begin{example}[Swapping components]
Let $D$ be a connected rational cone with a ray permutation $\sigma$
having rational positive lift $B$ with $B^2=2I$. In $D\oplus D$
the exchange $(u,v)\mapsto(B^{-1}v,Bu)$ is a rational involution.
Its ray group has trivial component stabilizer and its field is
rational. In contrast the permutation acting by $\sigma$ separately
on both components has field $\Q(\sqrt2)$, by restriction. One can
give the latter action a rational individual lift with blocks $B$
and $B^{-1}$. Its full determinant has absolute value one even though
a rational section does not exist for this permutation.
\end{example}

Connected examples with $B^2=2I$ are given in
Section~\ref{sec:model}. In this example the largest subgroup
description of Corollary~\ref{cor:index} can fail. The plain exchange
and the exchange with $B$ are rational involutions. Their product
induces the separate $\sigma$ action. Consequently the two rationally
splittable subgroups need not generate a rationally splittable subgroup.

\subsection{Polarity}

Let $C^*$ denote the dual cone of forms nonnegative on $C$.
The correspondence $T\mapsto T^{-T}$ is an isomorphism between
the groups of lifts. It preserves fields of definition. At the
permutation level, the ray kernel of $C$ is carried to the ray
kernel of $C^*$. Indeed fixing every ray fixes every face, in
particular every facet, and the converse follows by intersecting
incident facets. Hence the groups on vertices and on facets are
canonically identified. Compare also the role of transposition
in the slack description of dual cones \cite{GL}.

\begin{corollary}\label{cor:polar}
The least fields of corresponding permutation groups on dual cones
agree. In particular a rational polytope and its polar about a
rational interior point have the same field. All minimum vertex
counts in Theorem~\ref{front:cost} also hold as minimum facet
counts, simultaneously with minimum rank.
\end{corollary}

\begin{proof}
Contragredient sections work in both directions. After translation
by a rational interior point, assume $0$ is interior to $P$. The
section of $C^*$ by forms taking value one on $(1,0)$ consists
of the forms $(1,-y)$ with $y\cdot x\le1$ on $P$. This gives
the polar. Dualizing a direct sum gives the direct sum of the duals,
and conversely by biduality. Thus connectedness is preserved, and
the rank remains the same while the two counts are exchanged.
\end{proof}

\subsection{Several configurations at once}

The component transport proof gives another consequence of the
arithmetic formula. Let there be finitely many rational cones
with a specified groupoid of realizable permutations of rays. In
other words identities, compositions and inverses of the specified
arrows belong to the list. A compatible choice of linear maps
has identity maps for identities and respects composition.
For a real compatible lifting see also \cite{Ganz}.

\begin{proposition}\label{prop:groupoid}
The least field of a compatible lifting is the compositum of the
fields of the automorphism groups at one object in each isomorphism
class. One can choose charts over that field making every selected
map affine between the corresponding sections.
\end{proposition}

\begin{proof}
Necessity follows by restriction to loops. Choose one base object
in each class and one arrow to each of the others. Lift the arrows
individually over $\Q$, using the identity at the base object.
If $R_X$ is the chosen lift to object $X$ of the arrow $s_X$,
give the arrow $f:X\to Y$ the lift
\[
 R_Y L(s_Y^{-1} f s_X)R_X^{-1}.
\]
Here $L$ is a section of the group at the base object over its least
field. Composition follows by cancellation. On the base object take
a positive invariant form $\ell$ over the same field. Transport it
to $X$ as $\ell R_X^{-1}$. Now the lift of $f$ preserves the two
specified heights, giving the affine assertion.
\end{proof}

The possibility of taking inverses and returning to a single object
is used here. For maps to proper faces a prescribed image face is
part of the information, and it need not appear as a full object
of the same system. The explicit constructions below will make
the choice of maps compatible even for these noninvertible arrows.

\section{Connected realizations of prescribed fields}\label{sec:model}

\subsection{The lower bounds}

By Theorem~\ref{thm:sum} and Proposition~\ref{prop:class} every
least field has the form $K_A$ for a finite group of radical classes.
Fix such a group $A$ of order $h>1$. Suppose first that $K_A$
is the full field of a connected cone of rank $d$ having $v$
extreme rays.

The rank satisfies $d\ge h$. A simplicial cone of rank greater
than one is a direct sum of one-dimensional cones. Thus $v>d$.
In rank two every pointed full-dimensional polyhedral cone is
simplicial, by taking a positive section, which is a segment.
If $h\ge3$, the divisibility of every vertex orbit by $h$ gives
$v\ge2h$. For $h=2$ the rank is even by \eqref{valvectors},
so the rank-two exclusion gives $d\ge4$. The vertex count must
be even and strictly greater than $d$, hence $v\ge6$.

These bounds use only the existence of the symmetry subgroup
whose field is $K_A$. To obtain the exact \emph{full} field, the
construction must exclude enlargements caused by extra projective
permutations. The same bounds will give this exclusion.

\subsection{Two orbits of rays}

Choose representatives $b_a$ of the classes, with $b_1=1$. Use
one rational basis $(e_a)_{a\in A}$ if $h\ge3$ and two copies of
that basis if $h=2$. Write $m$ for the number of copies, $d=mh$,
and suppress the copy index when writing formulas that act in
each copy. Define rational matrices
\begin{equation}\label{monomial}
 B_g e_a=\frac{b_g b_a}{b_{ga}}e_{ga}.
\end{equation}
They are invertible, and the entries displayed are rational by
the multiplication law in $A$. In the auxiliary real basis
$f_a=e_a/b_a$, one has
\[
 B_g f_a=b_g f_{ga},\qquad |\det B_g|^{1/d}=b_g .
\]
Thus in that basis the normalized maps permute each copy regularly,
and multiplication of the matrices in \eqref{monomial} agrees with
the group law up to positive rational scalars.

Choose $w$ rational in the original basis with the following
properties in the real basis. All its coordinates are nonzero,
exactly one is negative, and their sum exceeds every positive
coordinate. This is a nonempty open condition. For example, take
one coordinate equal to $-1/2$ and all the others equal to $1$ in
the real basis and use density of the rational vectors in the original
basis. The strict inequalities hold since $d\ge3$.

Take the cone with the following generators:
\begin{equation}\label{rayset}
 \text{all }d\text{ basis vectors }e_a,\qquad
 \text{the }h\text{ vectors }B_gw\quad(g\in A).
\end{equation}
It is rational and full dimensional. The functional summing all
real-basis coordinates is positive on every generator. In the chart
defined by this form, the normalized basis rays are the standard
unit points in real-basis coordinates. The other points are
permutations of $w$ divided by its coordinate sum. Every coordinate
of such a point is less than one, and its negative coordinate
moves freely with $g$. Each unit is the unique maximizer of its
coordinate. Each additional point is the unique minimizer of its
negative coordinate. This proves that the cone is pointed and that
all $d+h$ rays are extreme.

The real section was used to prove extremality. To produce a rational
polytope, choose a rational form sufficiently near the summation form
that it remains strictly positive on the finite list. Normalize the
rational generators by this new form. The resulting section is
rational, with rank $d$ and $d+h$ vertices. Connectivity follows
from the single vector $w$, whose basis support meets every coordinate.

\begin{theorem}\label{thm:model}
The section of \eqref{rayset} has full field $K_A$. If $h\ge3$ its
projective permutation group is isomorphic to $A$ and acts regularly
on each of two vertex orbits. For $h=2$ its rank is four and its
number of vertices is six.
\end{theorem}

\begin{proof}
The maps $B_g$ preserve the cone and their permutations realize
$A$ faithfully on the basis rays. Thus the full field contains
$K_A$. When $h\ge3$, the rank is $h$, so no larger degree is
possible and Proposition~\ref{prop:ext} implies the asserted
group description. When $h=2$ the full degree is a multiple of
two, at most four, and divides six. Thus it must equal two.
\end{proof}

\begin{example}[A quadratic section]\label{ex:quad}
Take $A$ generated by the class of $\sqrt2$. In two copies of
the rational basis the nontrivial generator has matrix
\[
 B=
 \begin{pmatrix}
 0&2&0&0\\
 1&0&0&0\\
 0&0&0&2\\
 0&0&1&0
 \end{pmatrix},\qquad B^2=2I .
\]
Take $w=(-1,1,1,1)^T$. In real coordinates the sum is $2\sqrt2$,
strictly larger than the maximum positive coordinate $\sqrt2$.
The ordinary sum of the rational coordinates is positive on both
$w$ and $Bw=(2,-1,2,1)^T$. It gives a rational chart with six
vertices. In that chart $B$ realizes the desired permutation
projectively. In the real-basis sum chart $B/\sqrt2$ preserves
height. The least-field theorem excludes any rational chart for
that same permutation. This example uses extreme rays of a connected
pointed cone, so the square-root obstruction occurs for an actual
polytope.
\end{example}

\subsection{Variation at minimum size}

The equalities for the minimum size do not determine a projective
equivalence class. This can already be seen on the connected
construction with its labelled generating list.

\begin{proposition}\label{prop:many}
For every $A$ of order greater than one there are infinitely many
pairwise projectively inequivalent rational realizations of the
connected minimum rank and vertex count with field $K_A$. One
can require all of them to have the same combinatorial type.
\end{proposition}

\begin{proof}
Use the first copy and choose the negative coordinate at the
identity index. Fix $g\ne1$ in $A$. With respect to the rational
basis consider the ratio
\[
 \frac{w_1(B_gw)_g}{w_g(B_gw)_1}.
\]
It is unchanged by separate rescalings of the basis vectors and
of the last two rays. It is therefore invariant under projectivities
respecting the labelling, since the basis rays are included in
the labelling. In \eqref{monomial} the ratio is a positive fixed
rational factor times $w_1^2/(w_g w_{g^{-1}})$. Holding the other
coordinates rational and fixed, the open inequalities allow
$w_1$ to vary over a rational interval of negative numbers.
This gives infinitely many values.

Only finitely many relabellings are possible at the given size.
An unlabelled projective class therefore accounts for only finitely
many values of this invariant. Finally there are only finitely
many families of subsets of the vertex set, hence finitely many
face lattices at this size.
\end{proof}

\subsection{A model with the minimum number of facets}

The polar of a realization of Theorem~\ref{thm:model} gives a
connected realization with the minimum number of facets. For
$h\ge3$ the degree still equals the rank, so the group is regular
on each of two facet orbits. This also has a direct description.
Use the generators \eqref{rayset} as normals for homogeneous
inequalities. The resulting cone is the dual cone. Pair an interior
rational vector of the original cone with the variable in the dual
and impose value one. Every inequality cuts a facet, since the
corresponding generator is extreme. Thus one can work throughout
with rational inequalities if facet count is the desired measure.

\section{Optimal joins}\label{sec:cost}

\subsection{The cost of combining class groups}

Let $C$ be the direct sum of its connected components and use the full
permutation group. By Theorem~\ref{thm:sum}, a component with rational
field contributes nothing to the radical group. For each remaining
component $i$ write $A_i$ for the group of its field, $h_i=|A_i|$,
and let $d_i,v_i$ be the rank and ray count. The full group of
classes $A=\A(K(P))$ is the image of the multiplication map
\begin{equation}\label{surj}
 \prod_i A_i\longrightarrow A .
\end{equation}
This is a surjection because the compositum in
Corollary~\ref{cor:fieldops} has no further radical classes.
The map can have a kernel, for instance if two components contribute
the same field.

For a finite abelian group $B$ let $b(B)$ be the sum of its cyclic
prime-power orders, using the empty sum for the trivial group. These
orders will always refer to elementary divisors, with repetitions.
We recall the argument comparing these lists under surjection.

\begin{lemma}\label{lem:primary}
If $B\to A$ is surjective then $b(B)\ge b(A)$. If the two lists
of prime-power orders differ then $b(B)\ge b(A)+2$.
\end{lemma}
\begin{proof}
For each prime $p$ there is a surjection of the $p$-primary parts
$B_p\to A_p$, since the other summands have orders prime to $p$.
For each $j\ge1$ this gives a surjection
\[
 p^{j-1}B_p/p^jB_p\longrightarrow p^{j-1}A_p/p^jA_p.
\]
The dimensions over $\mathbb F_p$ count the cyclic factors of
order at least $p^j$. Thus in nonincreasing order the source list
dominates the target list entry by entry, and it is at least as
long. An extra factor costs at least two. Increasing a power
$p^a$, $a\ge1$, to a larger power costs at least $p^a(p-1)\ge2$.
Summing over the primes proves the claim.
\end{proof}

\begin{lemma}\label{lem:excess}
For each nontrivial connected contribution the two excesses
\[
 d_i-b(A_i),\qquad v_i-2b(A_i)
\]
are nonnegative. The following are lower bounds, with equality
simultaneously possible in the first three rows.
\[
\begin{array}{lcc}
\toprule
\text{elementary divisors of }A_i&\text{rank excess}&
 \text{ray excess}\\
\midrule
\text{one order at least three, or }(2,2)&0&0\\
(2,3)&1&2\\
(2)&2&2\\
\text{all other lists}&2&4\\
\bottomrule
\end{array}
\]
\end{lemma}

\begin{proof}
When $h_i=2$ use the special bounds $4,6$. When $h_i\ge3$ use
$d_i\ge h_i$ and $v_i\ge2h_i$. For two factors $a,b$ the excess
$ab-a-b$ equals $(a-1)(b-1)-1$, giving precisely the two small
exceptions. For three or more factors the product minus the sum
is increasing in each factor and is at least $2^j-2j\ge2$ for
$j\ge3$ factors. Attainment follows from Theorem~\ref{thm:model}.
\end{proof}

\subsection{Global lower bounds}

Rank and ray count add under direct sum. In the notation of
Theorem~\ref{front:cost}, $b=b(A)$. If
$b'=\sum_i b(A_i)>b$, then the preceding lemmas give
\[
 d\ge b+2,\qquad v\ge2b+4.
\]
This covers all correction terms in that theorem. Otherwise the
elementary divisors are exactly the original ones distributed
among the components. A factor of order two can be absorbed at
zero excess only as a member of a pair $(2,2)$. If their total
number $t$ is odd, at least one lies outside such a pair.
Its component has ray excess at least two. It has rank excess
at least two unless it belongs to a pair $(2,3)$, in which case
we charge one. This proves both required lower bounds, including
the case $u=0$. Components with rational field only increase the
costs.

\subsection{Realizing the minimum}

Choose internal cyclic primary factors of $A$. Pair factors of
order two among themselves as far as possible. If one is left,
group it with a factor of order three if such a factor exists,
and use it alone otherwise. Keep the remaining factors singly.
For each block $B$ in this partition, take the connected model of
Section~\ref{sec:model} for its field $K_B$. Take the direct sum
of the cones and a rational positive section.
Theorem~\ref{thm:sum} and Corollary~\ref{cor:fieldops} give
exactly $K_A$ as full field. The costs are those of the first
three rows of Lemma~\ref{lem:excess}, giving both equalities
\eqref{introd} and \eqref{introv}. For the trivial group take
one point. This finishes Theorem~\ref{front:cost}.

The proof also describes what is forced at the common optimum.

\begin{corollary}\label{cor:structure}
At simultaneous minimum rank and vertex count for a nonrational
field, the component groups form an internal direct product of
the full group of classes. No component has rational field.
Up to choices of primary decomposition and order of components,
the grouping is precisely the one just described. Every component
with field degree at least three has projective permutation group
regular on each of its two vertex orbits.
\end{corollary}

\begin{proof}
An extra elementary divisor or a larger one would force ray count
at least $2b+4$. Thus \eqref{surj} is a surjection between groups
of the same order. The lower bounds already hold on the components
with nontrivial fields, leaving no room for a rational one. If
$t$ is even only the first row of Lemma~\ref{lem:excess} is possible.
If $t$ is odd exactly one exceptional row is needed, and the rank
minimum distinguishes the second and third rows. There is no slack
in either sum. Every component of degree at least three consequently
has rank equal to degree, and twice as many vertices. Apply
Proposition~\ref{prop:ext}.
\end{proof}

\begin{example}
For $\Q(\sqrt2,\sqrt[3]{3})$, the elementary divisors $2,3$
give $b=5$, $t=u=1$. The minima are rank six and twelve vertices.
A separate quadratic model and cubic model would cost rank seven
and twelve vertices. Thus minimizing just the vertex count could
miss the rank optimum. For $\Q(\sqrt2,\sqrt3,\sqrt5)$ the divisors
are $2,2,2$ by \eqref{valvectors}. Rank eight and fourteen vertices
are optimal. Here a connected model has the optimal rank but needs
at least sixteen vertices.
\end{example}

\section{The largest degree within a size budget}\label{sec:budget}

A complementary optimization problem lets the field vary. Define
$g(1)=g(2)=1$, $g(5)=5$, and in the remaining cases put
\[
 g(3q)=3^q,\qquad
 g(3q+1)=4\cdot 3^{q-1},\qquad
 g(3q+2)=16\cdot 3^{q-2}.
\]
The last formula is used only for $q\ge2$.

\begin{theorem}\label{thm:max}
For positive integer bounds $D,V$, the largest possible value of
$[K(P):\Q]$ among rational polytopes with $\dim P+1\le D$ and
$|\verts P|\le V$ equals
\[
 g\left(\min\{D,\lfloor V/2\rfloor\}\right)
\]
if $V\ge2$, and equals one for $V=1$. The same maximum holds with
a facet budget instead of a vertex budget for $V\ge2$.
\end{theorem}

\begin{proof}
First $g(N)$ is the largest product of integers at least three
whose sum is at most $N$, including the empty product. For $N\ge3$
a maximizing nonempty list uses the whole sum, by increasing an
entry if necessary. An entry $a\ge6$ can be replaced by $3,a-3$
with strictly larger product. A five cannot occur together with
another entry. The replacements
\[
 (5,3)\mapsto(4,4),\qquad
 (5,4)\mapsto(3,3,3),\qquad
 (5,5)\mapsto(3,3,4)
\]
all improve the product. Three fours can also be replaced by four
threes. This leaves exactly the displayed solutions.

Let $h_i$ be the nontrivial component degrees. For each $h_i\ge3$
charge a part $h_i$. For each $h_i=2$ charge a part $3$. By the
connected lower bounds the sum of the parts is at most both $D$
and $\lfloor V/2\rfloor$. The global degree is at most
$\prod_i h_i$ by \eqref{surj}, hence at most the product of the
charged parts.

Conversely for each part $a$ in a maximizing list, choose a distinct
prime $\ell_a$ for that occurrence of the part. Use the connected
minimum model with field $\Q(\ell_a^{1/a})$. Its degree is $a$,
and the degrees multiply in the compositum by \eqref{valvectors}.
The direct sum spends the sum of the parts in rank and twice that
sum in vertices. A point works for the empty list and for $V=1$.
Duality gives the facet version.
\end{proof}

In particular the maximum degree at rank exactly $D\ge3$ with no
vertex restriction is $g(D)$, since the maximizing partition uses
all the rank. The maximum with exactly $V\ge6$ vertices and no
rank restriction is $g(\lfloor V/2\rfloor)$. For odd $V$ adjoin
one rank-one cone to the construction. Thus an exponential field
degree is possible with linear size, even though on every connected
component the degree is at most the component rank.

\begin{corollary}
For every integer $q\ge1$ the maximum degree with rank at most
$3q$ and at most $6q$ vertices is $3^q$. At equality the component
fields are independent cubic radical fields and every component
section is a hexagon.
\end{corollary}
\begin{proof}
The maximizing partition of $3q$ contains only threes. Charging
a quadratic component as a three would strictly increase the degree
bound, so each nontrivial degree is three. Equality of the product
with the degree means the class groups multiply directly, and
both size bounds are saturated by rank three and six rays in
each component. There is no rational component.
\end{proof}

\begin{remark}
Here independence means that the degree of the compositum is the
product of the degrees. A single common algebraic extension may
still contain all the fields. For example the model built from
distinct primes has a compositum generated by positive cube roots,
whether or not one also chooses an extension containing the complex
cube roots of unity. All fields in the chart problem are taken
inside $\R$.
\end{remark}

\section{Binary coordinates at simple vertices}\label{sec:her}

We now ask how the field calculation behaves on a class specified
by combinatorial data. Let $\Delta$ be hereditary on a finite set
$I$, with all singletons and the empty set present. Throughout put
$n=|I|$. Each $\chi_S$, $S\in\Delta$, is a vertex of $P(\Delta)$.
It is already extreme in the cube containing the whole polytope.
The origin and the units give dimension $n$. A nonempty polytope
with $n=0$ here is a point, for which the conclusions below hold
with empty index sets.

\subsection{The coordinate order}

The polytope is anti-blocking in the sense that $0\le y\le x$
coordinatewise and $x\in P(\Delta)$ imply $y\in P(\Delta)$. To
see this, express $x$ as the mean of $\chi_S$ for a random $S\in
\Delta$. Retain an element $i\in S$ independently with probability
$y_i/x_i$ when $x_i>0$ and discard it otherwise. By heredity the
result is still in $\Delta$, with characteristic vector of mean $y$.
Conversely any anti-blocking polytope with only binary vertices in
the nonnegative orthant comes from a hereditary family, permitting
the deletion of unused coordinates. Indeed all binary subvectors
of a vertex belong to the polytope and are extreme in the containing
cube. This accounts for the equivalence with the usual definition
of binary anti-blocking polytopes.

We use two elementary descriptions of the tangent cone at a vertex
$v$. The positive hull of $x-v$ for vertices $x$ is generated by
the incident edge directions. Its facets correspond to the facets
of the polytope through $v$. For a direct verification, choose a
linear functional strictly positive on every $x-v$ with $x\ne v$.
In a section at any positive value smaller than all these values
the translated polytope and the tangent cone agree. In fact the
sum of coefficients in a positive combination giving a section
point is less than one. The vertices and facets of the section
give the incident edges and facets, respectively. This also shows
that a vertex has exactly $n$ incident edges if and only if it
has exactly $n$ incident facets. We call such a vertex simple.

At zero the tangent cone is the nonnegative orthant, since it
contains all units and is generated by nonnegative vectors.
The origin is therefore simple, its neighbors are exactly the
units, and the facets through it are $x_i=0$.

\subsection{A local criterion}

For $s\in I$ set
\[
 C_s=\{i\in I\setminus\{s\}:\{i,s\}\notin\Delta\}.
\]
Two elements are called incompatible if their pair is missing.
For a member $S$ and $j\notin S$ put
\[
 D_j=S\cap C_j,\qquad S_j=(S\setminus D_j)\cup\{j\}.
\]

\begin{proposition}\label{prop:simple}
The vertex $\chi_S$ is simple if and only if
\begin{enumerate}
\item for every $s\in S$ the elements of $C_s$ are pairwise incompatible,
and
\item $S_j\in\Delta$ for every $j\notin S$.
\end{enumerate}
In this case its neighbors consist of the deletions of one member of
$S$ and the rows $S_j$. An affine unimodular map sending $\chi_S$
to zero and these neighbors to the units is given by
\begin{align}
 y_j&=x_j &&(j\notin S),\label{coords}\\
 y_s&=1-x_s-\sum_{j\in C_s}x_j &&(s\in S).\nonumber
\end{align}
All vertices are binary in these coordinates.
\end{proposition}

\begin{proof}
Suppose first that $\chi_S$ is simple. All $|S|$ deletions give
edges, since they are edges of the ambient cube with both endpoints
present. For $j\notin S$, express the vector $e_j-\chi_S$ as a
nonnegative combination of incident edge vectors. Every vector in
this combination is nonnegative outside $S$. Some edge must add
$j$, and no outside coordinate other than $j$ can increase on that
edge. This gives at least one more edge per $j$, exhausting the
available $n$ edges. Denote the edge vector at $j$ by
\[
 d_j=e_j-\sum_{s\in D'_j} e_s
\]
with $D'_j\subseteq S$. Use the $d_j$ and the deletion vectors
$-e_s$ as an affine basis at $\chi_S$.

The coefficients of a point in these coordinates are $y_j=x_j$
for $j\notin S$ and
\[
 y_s=1-x_s-\sum_{j\notin S,\ s\in D'_j}x_j\qquad (s\in S).
\]
They are nonnegative on the whole polytope by the tangent cone
description. A $j$ occurring in the sum is therefore incompatible
with $s$, and two such $j$'s are incompatible with each other.
A $j$ omitted from the sum occurs with $s$ at the endpoint of
$d_j$, hence is compatible. Since $s$ is compatible with all
other members of $S$, the indices in the sum are exactly $C_s$.
This proves the first condition, $D'_j=D_j$, and the second
condition.

Conversely assume both conditions. The inequalities $y_s\ge0$
in \eqref{coords} are valid because $\{s\}\cup C_s$ is a clique
of incompatible elements. Clearly also $y_j\ge0$. The transformation
has integral translation and triangular linear part with diagonal
entries $1$ or $-1$ in a suitable order. By the second condition
the image contains all the units as well as zero. Its tangent
cone at zero is the orthant, proving simplicity and the neighbor
description. The nonnegative coordinates of every vertex in
\eqref{coords} are integers at most one.
\end{proof}

The second condition in Proposition~\ref{prop:simple} tests only
one additional index at a time. Equivalently no minimal nonmember
of size at least three is contained in any $S\cup\{j\}$ for
$j\notin S$. Indeed such a minimal nonmember must include $j$
and must avoid $D_j$, since all its pairs are present. Conversely
a missing $S_j$ contains a minimal nonmember, and all pairs in
$S_j$ are present by construction.

\subsection{Reading the polytope from incidences}

\begin{theorem}\label{thm:aff}
An isomorphism of the face lattices of $P(\Delta)$ and $P(\Delta')$
is induced by exactly one affine isomorphism. Its linear part is an
integral matrix of determinant $\pm1$ after choosing orders of the
two ground sets.
\end{theorem}

\begin{proof}
The combinatorial isomorphism sends zero to a simple vertex $\chi_S$.
Use \eqref{coords} on the target and match its new units to the
source units according to the given neighbor bijection. Each facet
through zero misses exactly one incident neighbor. The polytope
determines this matching between facets and neighbors from its
face lattice. Thus the prescribed map matches the facets $x_i=0$
to the corresponding facets $y_j=0$.

For a source vertex the list of incident facets through zero tells
exactly which coordinates vanish. All other coordinates equal one.
The same reasoning in the $y$-coordinates applies to its target.
Thus the matching permutation of coordinate indices carries
every source vertex to its prescribed target in the new coordinates.
The inverse of \eqref{coords} completes the map, which is unimodular.
Faces are determined by their vertex sets, so the map realizes
the whole face-lattice isomorphism. Uniqueness follows from the
affinely independent set consisting of zero and its neighbors.
\end{proof}

For later use, the proof yields the following criterion independent
of which target vertex was chosen.

\begin{corollary}\label{cor:origin}
At a simple vertex $\chi_S$ the supports of the transformed vertices
in \eqref{coords} are hereditary precisely when there is some
hereditary model having an isomorphism of face lattices sending
its origin to $\chi_S$.
\end{corollary}
\begin{proof}
Necessity follows from the coordinate permutation in the proof of
Theorem~\ref{thm:aff}. For sufficiency, take the family of supports
itself. The transformed vertices include zero and all units.
\end{proof}

\begin{example}
The family of all proper subsets of a three-element set is hereditary.
Its singleton vertices are simple by Proposition~\ref{prop:simple}.
For $S=\{1\}$ the coordinate change complements the first coordinate.
The transformed list contains $(1,1,1)$, the image of the original
$(0,1,1)$, and omits $(0,1,1)$. Thus even a simple vertex need
not support a hereditary change of origin.
\end{example}

\section{Changes of origin and projective fibres}\label{sec:toggle}

\subsection{The allowable toggles}

Call $s$ switchable if the following hold.
\begin{enumerate}
\item The elements of $C_s$ are pairwise incompatible.
\item Each $U\in\Delta$ disjoint from $\{s\}\cup C_s$ satisfies
$U\cup\{s\}\in\Delta$.
\end{enumerate}
The second condition is equivalent to the absence of a minimal
nonmember of size at least three containing $s$. To see this,
take such a nonmember and remove $s$, or take a counterexample
to the adjunction condition and minimize the missing set inside
$U\cup\{s\}$.

For a switchable $s$ define $T_s$ to fix the coordinates other
than $s$ and act by
\begin{equation}\label{tog}
 (T_s x)_s=1-x_s-\sum_{j\in C_s}x_j.
\end{equation}
This is an affine involution. A member of the family containing
an element of $C_s$ contains exactly one such element and avoids
$s$. Its vertex is fixed. On the remaining vertices the map
toggles the membership of $s$ by heredity and the adjunction
condition. It is therefore an automorphism of the polytope.
Compatible switchable indices give commuting maps since neither
of the changed coordinates occurs in the other's defining sum.

\begin{theorem}\label{thm:tog}
Every face-lattice isomorphism $P(\Delta)\to P(\Delta')$ has the
unique form
\[
 \left(\prod_{s\in S} T_s\right)\circ \rho ,
\]
where $\rho$ is a relabelling carrying $\Delta$ to $\Delta'$,
and $S\in\Delta'$ consists of switchable elements of the target.
Conversely all these maps work. In particular two such polytopes
are combinatorially isomorphic precisely when the set families
are isomorphic.
\end{theorem}

\begin{proof}
Let $\chi_S$ be the image of zero. The first condition for each
$s\in S$ follows from Proposition~\ref{prop:simple}. For the
second, take $U\in\Delta'$ avoiding $\{s\}\cup C_s$.
At $\chi_U$ the new coordinate $y_s$ in \eqref{coords} is one.
By Corollary~\ref{cor:origin} we may set it equal to zero without
changing any other new coordinate and still have a vertex.
Since the $C_i$ for $i\in S$ are disjoint from $S$, the inverse
change simply adjoins $s$ to $U$. This proves switchability.

The coordinate change at $\chi_S$ is consequently the product
of the commuting involutions $T_s$. The coordinate permutation
remaining after this change is a relabelling by the proof of
Theorem~\ref{thm:aff}. The image of zero determines $S$ and
then the neighbors determine the permutation. Conversely a
relabelling followed by such a product preserves all faces.
\end{proof}

\subsection{The automorphism group}

On the switchable elements consider the graph in which an edge
means incompatibility. For two adjacent elements $s,t$, the
closed neighborhoods $\{s\}\cup C_s$ and $\{t\}\cup C_t$ in
the full incompatibility graph coincide. Indeed any element of
$C_s$ different from $t$ is incompatible with $t$, and conversely.
Thus the components $Q$ of the switchable graph are cliques, and
each has a common outside neighborhood $B_Q$ in the set $R$ of
nonswitchable elements. Write $\Delta_R$ for the restriction
of the family to $R$.

A member is specified by $U\in\Delta_R$ and, independently, a
choice from $Q\cup\{*\}$ for each $Q$ with $U\cap B_Q=\varnothing$.
Here $*$ means that no element of $Q$ is taken. On the other
cliques only the empty choice is allowed. For sufficiency, adjoin
the chosen elements successively. No chosen element is incompatible
with an earlier one from another clique or with an element of $U$.
Necessity follows from pair restrictions.

Let $J$ be the group of simultaneous permutations of $R$ and
of the collection of cliques preserving $\Delta_R$, the clique
sizes and the incidences $i\in B_Q$. The possibility of distinct
cliques having identical neighborhoods is included in this
definition.

\begin{corollary}\label{cor:group}
There is a semidirect product decomposition
\[
 \Aut_{\rm comb}P(\Delta)\simeq
 \left(\prod_Q \Sym(Q\cup\{*\})\right)\rtimes J.
\]
In particular the group order is $|\Aut\Delta|\prod_Q(1+|Q|)$.
\end{corollary}

\begin{proof}
A factor $\Sym(Q\cup\{*\})$ permutes the available choices and
acts trivially on members where the choice is unavailable.
The transpositions with $*$ act by \eqref{tog}, and the internal
permutations of $Q$ are relabellings. These commuting factor
actions are jointly faithful by taking $U=\varnothing$ and
all possible choices. Lift an element of $J$ by fixing an order
on each clique and using the order-preserving bijection on matched
cliques. This gives a homomorphism by uniqueness of those bijections.
It normalizes the product of the factors and has trivial intersection
with it. Indeed the factors leave the $R$-part fixed and act separately
on each choice coordinate. A lift acting this way fixes all of $R$
and cannot permute distinct choice coordinates, as is seen over the
empty $R$-part.

A relabelling preserves switchability and induces an element of $J$.
Modulo the lift it acts by permutations internal to the cliques.
Thus Theorem~\ref{thm:tog} gives the whole group. The order formula
also follows directly by counting the possible images of zero.
\end{proof}

\subsection{The kernel of the projective action}

In rank $n+1$ use the homogeneous basis
\[
 b_0=(1,0),\qquad b_i=(1,e_i)\quad(i\in I).
\]
For every $S\in\Delta$ one has
\begin{equation}\label{supports}
 (1,\chi_S)=\sum_{i\in S} b_i-(|S|-1)b_0 .
\end{equation}

\begin{proposition}\label{prop:fib}
Let $a$ be the number of indices belonging to no allowed pair.
The projectivities inducing a fixed face-lattice automorphism
form a coset of a group isomorphic to $(\rp)^a$. In particular
if $a=0$ every projective isomorphism between two hereditary
models is the unique unimodular affine isomorphism inducing
its vertex permutation. In all cases $K(P(\Delta))=\Q$.
\end{proposition}

\begin{proof}
A projectivity fixing the vertices has a positive diagonal lift
in the indicated basis. For an allowed pair $\{i,j\}$,
\eqref{supports} forces equality of the diagonal entries at
$0,i,j$. These equalities suffice for every larger set by
heredity. After normalizing the entry at zero to one, the remaining
free positive scalars are precisely the $a$ indicated entries.
Every such map preserves the cone. For any prescribed isomorphism
compose with the inverse of the unique affine realization to
reduce to this calculation. The affine realizations are rational
and unique, so they give a group section preserving the ordinary
height form.
\end{proof}

This finishes Theorem~\ref{front:her}. The distinct notions of
rigidity in this result can be illustrated on graphs and matroids.

\begin{example}[Stable sets]
For the stable sets of a finite simple graph, $C_s$ is the neighborhood
of $s$. The minimal nonmembers are edges, so switchability is exactly
the condition that the neighborhood is a clique. The free projective
parameters belong to universal vertices. Thus for a graph with
neither simplicial nor universal vertices the combinatorial and
projective isomorphisms of its stable-set polytope with another such
model are precisely graph isomorphisms acting by coordinate
permutations. At the other extreme a complete graph on $n$ vertices
gives a simplex with combinatorial group $\Sym(n+1)$ and $n$
positive projective parameters.
\end{example}

\begin{example}[Independent sets]
For the independent sets of a loopless matroid the incompatible
neighbors of $s$ are its parallel mates, automatically pairwise
incompatible. The second criterion is that $s$ belong to no
circuit of size at least three. The classification applies with
no assumptions on representability. For the uniform matroid of
rank $r$ on $n$ elements with $2\le r<n$, every element occurs in
a circuit of size $r+1$ and in an allowed pair. Hence all projective
symmetries come from permutations of the ground set.
\end{example}

\section{A binary model with two levels}\label{sec:binary}

For a graph $H$ on a finite set $I$, put $p_{ij}=e_i+e_j$
for $ij\in E(H)$ and
\begin{equation}\label{doig}
 B(H)=\conv\bigl(\{0\}\cup\{e_i:i\in I\}
                       \cup\{p_{ij}:ij\in E(H)\}\bigr).
\end{equation}
This is Doignon's polytope \cite{Doignon}. Here the edges specify
\emph{allowed} pairs. No triple is allowed, even if it spans a
triangle. The polytope is hereditary and has dimension $N=|I|$.
If $H$ has no isolated vertex, the homogenization cone is connected
by \eqref{supports} and its projective kernel is trivial. We will
use bipartite $H$ to impose a further restriction on the facets.

\subsection{The facet list}

For any subset $U\subseteq I$, setting coordinates outside $U$
equal to zero gives a coordinate face canonically equal to $B(H[U])$.
These are exactly the nonempty faces containing zero, since the
facets through zero are coordinate facets and every face is the
intersection of the facets containing it.

\begin{lemma}\label{lem:facets}
If $H$ is bipartite, the facets of $B(H)$ comprise the coordinate
facets and the facets with equations
\begin{equation}
 \sum_{i\in S} x_i=1,\qquad
 S\text{ a maximal independent set of }H ,
\end{equation}
for $N>0$. In particular $B(H)$ is two-level.
\end{lemma}
\begin{proof}
An inequality for a facet away from zero can be written
$c\cdot x\le1$. A negative coefficient would force every tight
vertex to have zero in that coordinate, since otherwise one could
delete it and exceed the bound. This would put the facet inside
a distinct coordinate facet. Therefore
\[
 0\le c_i\le1,\qquad c_i+c_j\le1\quad (ij\in E(H)).
\]
For a bipartition $U,V$ and $0<t<1$ use the independent set
\[
 S_t=\{i\in U:c_i\ge t\}\cup\{j\in V:c_j>1-t\}.
\]
Its incidence vector averages to $c$ for uniform $t$. Every listed
vertex intersects $S_t$ in at most one element, in the sense
of supports. Thus each tight vertex for $c$ is tight for every
indicator occurring on an interval of positive length. Since a
facet determines its normalized supporting equation, each such
indicator equals $c$. If this independent set had a strict
independent enlargement, every tight vertex would have zero in
an added coordinate. Again the given facet would lie in a distinct
coordinate facet. This proves maximality.

Conversely, for maximal independent $S$, the units on $S$ are tight.
For each $j\notin S$ choose a neighbor $i\in S$ by maximality and
take $p_{ij}$. These $N$ tight vectors are linearly independent,
first by the coordinates outside $S$ and then by the unit vectors
on $S$. They span the required affine hyperplane. Finally all the
forms in the facet list, including coordinates, take only values
zero and one on the vertices.
\end{proof}

The bipartite condition is significant. If $H$ is a triangle then
the inequality $\sum_i x_i\le2$ is a facet, and the values are
zero, one and two. In the bipartite case the maximal independent
sets of $H$ are exactly the maximal cliques of the complement.
Thus Lemma~\ref{lem:facets} also follows from the stable-set
description for perfect graphs. The averaging argument here
proves exactly the case needed.

\subsection{Uniqueness of the simple vertex}

Assume that for every vertex $u$ there is an edge with both
endpoints outside the closed neighborhood of $u$. Then $u$ belongs
to two different maximal independent sets, by extending it with
one endpoint or the other. If $H$ is bipartite and has this
property, $e_u$ belongs to $N-1$ coordinate facets and at least
two further facets. A vertex $p_{uv}$ belongs to $N-2$ coordinate
facets and at least four others, since the maximal independent sets
containing the two endpoints are disjoint collections. Consequently
zero is the only simple vertex. In particular it is the unique
vertex of minimum skeleton degree, and this degree is $N$.

\subsection{Edges and labels}

The following adjacency criteria are useful for controlling the
whole skeleton, following \cite[Propositions 1 and 3]{Doignon}.

\begin{lemma}\label{lem:neighbors}
Zero is adjacent precisely to the units. Among the units,
nonadjacency means adjacency in $H$. The nonneighbors of $p_{uv}$
among the units have index set
\[
 S_{uv}=(N_H(u)\cup N_H(v))\setminus\{u,v\}.
\]
Two distinct sums sharing an index are adjacent. When $H$ is
bipartite, sums on disjoint edges are nonadjacent precisely when
the two edges are opposite on a four-cycle of $H$.
\end{lemma}

\begin{proof}
The origin and the units can be tested on the coordinate faces on
one or two indices, which are segments, triangles or squares. For
a sum the units at its endpoints are adjacent by cube edges. For
another index $k$ adjacent to $u$, the relation
\[
 e_k+p_{uv}=p_{ku}+e_v
\]
rules out adjacency. In fact a maximizing functional for the two
vertices on the left would have to maximize also at the two vertices
on the right. The same applies with $v$ instead. If $k$ sees
neither endpoint, assign weight two at $k$, one at each endpoint
and minus three elsewhere. Only $e_k$ and $p_{uv}$ maximize.

The face with a specified coordinate one is the simplex on its
unit and the edge sums using it, proving adjacency with a shared
index. For disjoint edges restrict to their four indices. Two
cross edges pairing the endpoints give a parallelogram and prevent
adjacency. With a bipartition there are at most two possible cross
edges, and if both are present they give exactly this obstruction.
If neither is present, weight all four endpoints one and all
others minus three. If just one is present, give its endpoints
weight one and the other two weight two, keeping the negative
weights elsewhere. In either case the desired pair alone maximizes.
\end{proof}

\begin{corollary}\label{cor:diam}
For bipartite $H$ with at least one edge, the skeleton of $B(H)$
has diameter two.
\end{corollary}
\begin{proof}
Two units reach each other through zero. A sum reaches zero via
an endpoint. A nonadjacent pair consisting of $e_k$ and $p_{uv}$
has common neighbor $p_{ku}$ after interchanging $u,v$ if needed.
Two nonadjacent sums have the sum on a cross edge as a common
neighbor. Zero and any sum witness that the diameter is not one.
\end{proof}

\begin{proposition}\label{prop:recover}
Suppose two bipartite graphs without isolated vertices satisfy the
closed-neighborhood condition above and the sets $S_{uv}$ are
distinct within each graph. Then every isomorphism of the skeletons
of their polytopes \eqref{doig} is induced by exactly one graph
isomorphism. All combinatorial, projective, affine and Euclidean
isomorphisms are induced by those same coordinate permutations.
\end{proposition}

\begin{proof}
The minimum degree determines $N$ and singles out zero. Its neighbors
recover the units and the induced nonadjacencies recover the graph.
The resulting coordinate permutation acts on every vertex of the
polytope, preserving its faces. Composing with its inverse, we may
assume that the skeleton map fixes zero and the units. It then fixes
each sum by its label. A combinatorial map is determined by the
vertex action and the projective kernel is trivial by
Proposition~\ref{prop:fib}. The coordinate realizations preserve
the Euclidean metric, proving all the assertions.
\end{proof}

For later discussion we record the affine consequence of two levels
in general. This is the normalized slack argument of
\cite[Lemma 5]{Bohn}, with a specified isomorphism. For a
positive-dimensional bounded polytope with this property, take for
each facet its affine slack function, zero on the facet and scaled
to one at the other vertices. The resulting affine map into a
coordinate space indexed by the facets is injective, since the
facet normals span the dual of the translation space by boundedness.
The image vertices are the binary vectors of nonincidences. An
isomorphism of face lattices permutes these vectors by a coordinate
permutation and thus extends to an affine isomorphism of the spans.
For rational polytopes the resulting map has rational coefficients
by matching affine bases. In particular the least field of any
rational two-level polytope is $\Q$. The conclusion applies also
to every nonempty face. Indeed each facet of a face is cut out
by a facet of the whole polytope, and the same two levels restrict.

\section{A construction linear in vertices and edges}\label{sec:marked}

\subsection{The auxiliary graph}

Let $T$ consist of a path $A,B,C,D$ with separate pendant paths
of lengths $3,5,4,6$ attached at these four vertices respectively.
Lengths count edges. Thus $T$ has $22$ vertices and $21$ edges.
For each vertex $i$ of the given graph $G$ add a path
\[
 L_i\;-\;a_i\;-\;b_i\;-\;R_i .
\]
Join $L_i$ to both $A,C$, and $R_i$ to both $B,D$. For each
edge $ij$ of $G$ add $L_iR_j,L_jR_i$. These are the only added
edges. Write $H_G$ for the result. It is bipartite, with
$A,C,R_i,a_i$ in one part and $B,D,L_i,b_i$ in the other,
extending alternately along the pendant paths. If $G$ has $n$
vertices and $m$ edges, then
\[
 |V(H_G)|=4n+22,\qquad |E(H_G)|=21+7n+2m.
\]
We use the pointed polytope
\begin{equation}\label{marked}
 P_G=B(H_G),\qquad z_G=\frac1{23}\sum_{u\in V(T)}e_u .
\end{equation}
The point is the mean of the $22$ indicated units and zero.
By \eqref{doig} the number of vertices is $11n+2m+44$.

\begin{lemma}\label{lem:aux}
Every graph isomorphism $H_F\to H_G$ is induced uniquely by an
isomorphism $F\to G$. The induced maps fix $T$ pointwise.
\end{lemma}

\begin{proof}
The vertex count gives $n$. For $n>0$ the vertices of degree at
least three are exactly the four anchors $A,B,C,D$ and the copies
$L_i,R_i$. Starting at each leaf and walking to the first vertex
of degree at least three recovers the four anchors individually
by their distinct lengths. Thus the whole base tree is identified.
Among the remaining vertices, adjacency to $A,C$ identifies the
left copies, and adjacency to $B,D$ the right copies. A path
through two degree-two internal vertices outside the base matches
one left and one right copy uniquely. The direct edges between
copies now recover $G$.

If $n=0$, the only two branch vertices of $T$ have respective
pairs of outer arm lengths $\{4,5\}$ and $\{4,7\}$. They are
fixed individually and the arms at each are distinct. Thus $T$
itself is rigid. The converse construction is by relabelling
the four copies at each vertex.
\end{proof}

\subsection{Checking that the skeleton creates no extra maps}

The closed-neighborhood condition of Section~\ref{sec:binary}
holds for $H_G$. For any vertex use the last edge of a pendant
path different from its own, choosing a path away from the vertex
if it is an anchor. Both endpoints lie outside its closed neighborhood.
In particular the origin is identifiable in the unmarked skeleton.

\begin{lemma}\label{lem:labels}
No two distinct edges of $H_G$ have equal labels $S_{uv}$.
\end{lemma}

\begin{proof}
For incident edges a nonshared endpoint belongs to the other
edge's label and is absent from its own. Suppose disjoint edges
$uv,st$ have the same label, with $u,s$ in one part of the
bipartition. Comparing separately in the two parts gives
\begin{align}
 N(u)\setminus\{v\}&=N(s)\setminus\{t\},\label{equalneigh}\\
 N(v)\setminus\{u\}&=N(t)\setminus\{s\}.\nonumber
\end{align}
If the first sets are empty, $u,s$ are leaves. The second sets
cannot also be empty since $H_G$ is connected with more than
two vertices. A common neighbor in the second sets gives distance
at most four between the leaves, impossible since they lie at the
ends of distinct arms of lengths at least three. The other case
with empty sets is symmetric.

Otherwise choose a common neighbor in each line of
\eqref{equalneigh}. Neither is among the four endpoints and the two
are distinct by bipartiteness. Together with the two edges they
give a six-cycle. In particular neither edge lies on a pendant
path. An anchor endpoint is now impossible. Its first pendant
neighbor would have to see another endpoint of a cycle, although
the only neighbor of that pendant vertex off the pendant path
is the anchor.

This leaves four types of edges. The table shows the intersection
of the label with the anchor set and the additional indices that
recover the edge within its type.
\[
\begin{array}{lll}
\toprule
 \text{edge}& S_{uv}\cap\{A,B,C,D\} &\text{distinguishing indices}\\
\midrule
 L_i a_i & \{A,C\} & b_i\\
 a_i b_i & \varnothing & L_i,R_i\\
 b_i R_i & \{B,D\} & a_i\\
 L_i R_j & \{A,B,C,D\} & a_i,b_j\\
\bottomrule
\end{array}
\]
For example $L_i$ sees just $a_i$ among the internal vertices
and $R_j$ sees just $b_j$. This accounts for the last row even
when $G$ is complete. The table contradicts equality for distinct
edges.
\end{proof}

It follows by Proposition~\ref{prop:recover} and
Lemma~\ref{lem:aux} that every isomorphism of the skeletons
$P_F\to P_G$ is induced by a unique graph isomorphism $F\to G$.
This conclusion does not need the distinguished points. In
particular $B(T)$ has trivial combinatorial and projective
automorphism groups. By Lemma~\ref{lem:facets} and
Corollary~\ref{cor:diam} these are binary two-level polytopes
of diameter two.

\subsection{Recovering embeddings from the point}

We use a projective isomorphism onto a face in the following
precise sense. For polytopes $P,Q$ its data are a nonempty face
$D\le Q$ and a projectivity of the spans carrying $P$ onto $D$.
The image determines the face. A map to a face of $P$ followed
by such an isomorphism again gives a map onto a face of $Q$,
since projectivities taking one polytope onto another preserve
faces. This last fact follows from positive homogenization.
For a pointed map we require the actual image of the point to be
the target point, without any additional extension to the
ambient target.

\begin{proposition}\label{prop:marked}
Induced graph embeddings $F\hookrightarrow G$ are in bijection
with projective maps of $P_F$ onto faces of $P_G$ taking $z_F$
to $z_G$. Every such map is the coordinate inclusion given by
the graph embedding.
\end{proposition}

\begin{proof}
The smallest face containing $z_G$ is the coordinate face on $T$.
Indeed every supporting equality holding at $z_G$ holds at all
$23$ vertices defining the average. They span the coordinate
face and the average belongs to it. The same description holds
in every face containing that point.

The given map therefore carries the base face onto the base face.
The restriction fixes the base pointwise by its projective
rigidity. In particular it fixes the origin, so the target face
is a coordinate face on some $U\supseteq V(T)$. At the origin
the neighbors are the units, and the coordinate squares and
triangles on pairs of units determine the induced graph on $U$.
We obtain an induced embedding of $H_F$ into $H_G$ fixing $T$.

Only left copies outside the base see the two anchors $A,C$, and
only right copies see $B,D$. Thus the two types of copies are
preserved. The internal vertices of the short paths have no
anchor neighbors. Among vertices outside the base with this
property each $L_i$ sees only $a_i$, and each $R_i$ sees only
$b_i$. The edge between the internal vertices requires the same
index on both sides. The direct edges and nonedges between left
and right copies now give precisely an induced embedding of
$F$ in $G$.

The corresponding coordinate map agrees with the original map
on zero and the units, hence on the opposite corners of all
coordinate squares. The projective kernel on the source is
trivial by Proposition~\ref{prop:fib}, as every coordinate is in
an edge. The maps thus agree on the entire polytope.

Conversely any induced graph embedding gives a coordinate
inclusion with zeros in all unused positions. Its image is the
coordinate face on the base and the selected copies, and it
carries the given average to the required average.
\end{proof}

All coordinate inclusions are isometric, and their compositions
agree with the inclusions for the composite embeddings. This
proves the first part of Theorem~\ref{front:graph}. For a fixed
target, the image faces obtained as the source varies are indexed
by all subsets of $V(G)$. Their intersections correspond to
intersections of subsets, with the base face for the empty subset.
The next construction removes the condition on the point.

\section{Locating the origin in an unmarked face}\label{sec:locate}

\subsection{The augmented bipartite graph}

Let $H$ be bipartite with fixed parts $U,V$. Add a vertex
$\alpha$ on the $U$ side and a vertex $\beta$ on the $V$ side.
Include all edges from each added vertex to the opposite part,
including $\alpha\beta$. Denote the enlarged graph by $\Aug$.
A vertex joined to every vertex in the other part will be called
universal across the bipartition.

The edge polytope of $\Aug$ has vertices
$\widetilde e_u+\widetilde e_v$ for $uv\in E(\Aug)$ in coordinates
indexed by $V(\Aug)$. Deleting the two added coordinates identifies
this polytope affinely with $B(H)$. Indeed the sum in each part
is one, so the missing coordinates are recovered by subtracting
the corresponding partial sums from one. Under this identification
the labels are
\begin{equation}\label{edgeid}
 \begin{array}{c|cccc}
 \text{vertex of }B(H)&0&e_u&e_v&p_{uv}\\
 \hline
 \text{edge of }\Aug&\alpha\beta&u\beta&\alpha v&uv
 \end{array}
 \qquad(u\in U,\ v\in V).
\end{equation}
In particular the coordinate square from an edge $uv$ corresponds
to a four-cycle of $\Aug$.

\begin{lemma}\label{lem:support}
Let $D$ be a nonempty face of $B(H)$. Let $M$ be the graph whose
edges are the labels \eqref{edgeid} of its vertices, with just
the endpoints of these edges as vertex set.
\begin{enumerate}
\item If $M$ is connected then $M$ is induced in $\Aug$.
\item Any quadrilateral two-face has as labels the four edges of
a four-cycle. Opposite vertices of the quadrilateral correspond
to opposite edges.
\end{enumerate}
\end{lemma}

\begin{proof}
In the edge model, a functional exposing $D$ assigns numbers $c_i$
to the graph vertices. The selected edges are exactly those for
which $c_i+c_j$ attains its maximum. On a connected component
of the selected graph all the numbers on the same side are equal
by following paths of even length. Thus for a connected selected
graph all edges of $\Aug$ between its vertices attain the maximum.

For the second assertion the four edge vectors are affinely
dependent. Vectors on the edges of a forest are linearly independent,
as removing a leaf shows inductively. Hence there is a cycle, and
four edges in a simple bipartite graph require that it be a
four-cycle using the whole list. The sums of the two opposite
pairs are equal, so the diagonals meet at their common midpoint.
This proves the pairing assertion without requiring the given
map of face lattices to preserve midpoints.
\end{proof}

\subsection{Forcing a coordinate face}

Here is a sufficient condition that applies to every isomorphism
onto a face. The forbidden graph in the target is a subgraph,
without any induced condition.

\begin{theorem}\label{thm:apex}
Let $H,H'$ be connected bipartite graphs. Suppose that $H$
contains a four-cycle and has no vertex universal across the
bipartition. Suppose $H'$ contains no $K_{2,3}$. For every
face-lattice isomorphism of $B(H)$ onto a face of $B(H')$,
the image of zero is zero and the image face is a coordinate
face. The isomorphism is induced by a unique induced graph
embedding $H\hookrightarrow H'$. Conversely every induced
embedding gives such a map.
\end{theorem}

\begin{proof}
Write $M$ for the graph of labels of the image face in the
augmented target, and let $ab$ be the label of the image of
zero. Every unit of the source belongs to a coordinate square
with zero, since $H$ has no isolated vertices. On that square
it is a neighbor of zero. By Lemma~\ref{lem:support}, its image
has as label an edge sharing exactly one endpoint with $ab$.
Write $w_i$ for its other endpoint when the unit is $e_i$.

These $w_i$ are distinct. The side of $w_i$ specifies which
endpoint of $ab$ is used, and the edge labels of different
images are distinct. For each $ij\in E(H)$ the image of $p_{ij}$
has label $w_i w_j$, since it lies opposite $ab$ in the four-cycle
of the image square. In particular the assignment $i\mapsto w_i$
respects the bipartition up to a global interchange, by
connectivity of $H$.

We have exhausted the image vertices. Thus $M$ is precisely a
copy of $\Aug$, with $a,b$ as its two added vertices. It is
connected and induced in $\widehat{H'}$ by
Lemma~\ref{lem:support}. Its only universal vertices across the
bipartition are $a,b$, since $H$ has none.

The four-cycle in $H$ together with the two added vertices gives
a $K_{3,3}$ in $M$. Every $K_{3,3}$ in $\widehat{H'}$ must contain
\emph{both} added vertices of the target. Otherwise at most one
of its vertices was added to $H'$, and deleting that vertex if
necessary leaves a $K_{2,3}$ in $H'$. Hence both target additions
lie in $M$. As $M$ is induced, each is universal across its
bipartition. They must be $a,b$. By \eqref{edgeid} this proves
that zero maps to zero.

The image is now the coordinate face on the $w_i$. They induce
a copy of $H$ in $H'$, and the coordinate inclusion agrees with
all the vertex labels found above. This proves existence and
uniqueness of the indicated embedding. Conversely the inclusion
for an induced embedding carries the listed vertices onto all
vertices of its coordinate face, as required.
\end{proof}

The argument does not appeal to a reconstruction theorem for
arbitrary edge polytopes. It uses all squares through a single
vertex to recover a connected selected graph. The absence of
extra edges in this graph is essential. Without inducedness a
vertex universal in the ambient graph might fail to be universal
among the selected edges.

\begin{corollary}\label{cor:apex}
Under the hypotheses of Theorem~\ref{thm:apex}, the same
correspondence holds for projective, affine and isometric maps
onto faces.
\end{corollary}
\begin{proof}
For an induced graph embedding the coordinate inclusion is an
isometry. Every projective map gives a face-lattice isomorphism.
After composing with the inverse of the agreed coordinate
inclusion it therefore fixes every source vertex. The projective
kernel is trivial since every vertex of $H$ occurs in an edge.
\end{proof}

\section{A rigid frame for unmarked embeddings}\label{sec:frame}

\subsection{A graph made of squares}

Start with a square on successive vertices $a,b,c,d$. To attach
a square at an edge $uv$, keep that edge and add the three edges
of a path from $u$ to $v$ through two new vertices. For repeated
attachments on one arm, the next edge of attachment is always
the opposite edge of the last square, namely the edge between
the two vertices added most recently. Attach one square at
$ab$, two in succession starting at $bc$, and three in succession
starting at $cd$. Attach none at $da$. Call the resulting graph
$T_0$. It has $16$ vertices and $22$ edges, is bipartite with
eight vertices in each part, and has maximum degree four.

\begin{lemma}\label{lem:frame}
The graph $T_0$ is rigid, has no $K_{2,3}$ subgraph, and its
vertices are the union of the vertices on its seven designated
squares. These are its only four-cycles.
\end{lemma}
\begin{proof}
At any attachment a new four-cycle must use both new vertices,
since they have degree two at that step. It must therefore use
the attaching edge to close, and is exactly the added square.
No two distinct designated squares share more than one edge.
A $K_{2,3}$ contains two distinct four-cycles sharing a path of
length two, so is impossible.

On the squares form the adjacency graph for sharing an edge.
It is a tree with a central vertex of degree three and arms of
lengths one, two and three. Every square is therefore fixed
setwise by every graph automorphism. Each shared edge is fixed
setwise. The three successive shared edges in the central square
fix that square pointwise, by their intersections. An automorphism
of a square fixing both endpoints of one edge is the identity.
Propagate this fact along each arm.
\end{proof}

\subsection{Encoding adjacency and nonadjacency}

For a finite simple graph $G$, build $D_G$ as follows.
\begin{enumerate}
\item Retain $T_0$. For every vertex $i$ add a separate path
of length six from $a$ to $c$. Its five internal vertices are
new, with midpoint $x_i$.
\item For every unordered pair of distinct indices $i,j$ add
a separate path between $x_i$ and $x_j$. Use length six if
$ij$ is an edge of $G$ and length eight otherwise. All internal
vertices of these paths are new and pairwise disjoint between
paths.
\end{enumerate}
Use the midpoint labels as part of the description only. None
will be marked in the polytope.

\begin{lemma}\label{lem:dg}
The graph $D_G$ is connected and bipartite. It has no universal
vertex across its bipartition and no subgraph $K_{2,3}$. Its only
four-cycles are those of $T_0$.
\end{lemma}
\begin{proof}
The vertices $a,c$ lie on the same side, and all $x_i$ lie on
the opposite side. All added paths have even length, giving the
bipartition. The graph is connected. Each side has at least
$8+2n$ vertices. The degrees of frame vertices are at most $4+n$,
the midpoint degrees are $n+1$, and all other new vertices have
degree two. Thus there is no universal vertex across the two parts.

A cycle using the interior of a path between midpoints traverses
that entire path and so cannot be a four-cycle. A cycle avoiding
all these interiors and using a new vertex must traverse a
length-six path from $a$ to $c$. This too is impossible in four
steps. The four-cycle assertion and the $K_{2,3}$ exclusion follow
from Lemma~\ref{lem:frame}.
\end{proof}

\begin{proposition}\label{prop:enc}
For every $F,G$, restrictions to the midpoints and extensions
along the indicated paths give inverse bijections
\[
 \emb_{\rm ind}(D_F,D_G)
       \ \longleftrightarrow\ \emb_{\rm ind}(F,G).
\]
Here $\emb_{\rm ind}$ denotes the set of induced graph embeddings.
These bijections commute with composition.
\end{proposition}
\begin{proof}
Every vertex of the source frame belongs to a four-cycle.
Its image lies in the target frame by Lemma~\ref{lem:dg}.
Since the frames have equal size, the restriction is an
automorphism under the given identification, hence the identity.
No other source vertex can map into the frame.

Each length-six source path from $a$ to $c$ with internal vertices
outside the frame must map to one of the designated length-six
paths. In fact the first step out of $a$ fixes a path, and two
more steps are forced up to the midpoint. The only way to arrive
at $c$ in three further steps is to continue on the same path.
A detour toward another midpoint would require six steps even
to reach that midpoint. This proves that the map sends
$x_i$ to some $x_{\rho(i)}$ for an injection $\rho$ and uniquely
determines the map between the paths through them.

Both neighbors of $x_{\rho(i)}$ along the path from $a$ to $c$
have now been used. A path from $x_i$ to $x_j$ must start along
one of the target paths between midpoints. It must traverse the
entire path since all internal vertices there have degree two
and its end is a midpoint. It cannot traverse two such paths,
which would require at least twelve steps. If the first path
ends before the required length, leaving via a path toward the
frame also cannot reach a different midpoint within the remaining
two steps. Hence it is the designated path between $x_{\rho(i)}$
and $x_{\rho(j)}$, with exactly the source length. The two
lengths record edges and nonedges, so $\rho$ is an induced
embedding.

Conversely an induced embedding specifies the vertex paths and
the pair paths uniquely by their ends. The map preserves the
frame, and on the selected vertices no extra edges can occur.
Indeed any unused pair path has new interior vertices and has
no edge with both ends among the chosen vertices. The same
holds for unused vertex paths. The extensions along paths are
unique for the ordered images of the ends, giving compatibility
with composition, including when a pair is reversed.
\end{proof}

\subsection{The unmarked assignment}

Write $Q_G=B(D_G)$. By construction,
\begin{align}
 |V(D_G)|&=16+5n+5m+7r,\\
 |E(D_G)|&=22+6n+6m+8r,
\end{align}
where $r$ counts unordered nonedges. Adding these quantities
and one gives $39+11n+11m+15r$ vertices of $Q_G$. Its rank is
$17+5n+5m+7r$. It is binary and two-level with skeleton diameter
two by Lemma~\ref{lem:facets} and Corollary~\ref{cor:diam}.

\begin{proof}[Completion of Theorem~\ref{front:graph}]
All pairs $D_F,D_G$ satisfy the hypotheses of
Theorem~\ref{thm:apex} by Lemma~\ref{lem:dg}. Apply that theorem
and Corollary~\ref{cor:apex}, then use Proposition~\ref{prop:enc}.
The prescribed coordinate inclusions compose exactly. This gives
the second assertion without a marked point. The first was proved
in Section~\ref{sec:marked}.
\end{proof}

Two consequences clarify what is and is not counted by the
correspondence.

\begin{corollary}\label{cor:copies}
In $Q_G$ the faces combinatorially isomorphic to some $Q_F$
are in bijection with subsets $S\subseteq V(G)$. The corresponding
face has type $Q_{G[S]}$. Its inclusion in $Q_G$ is the coordinate
inclusion on the frame and the paths indexed by $S$ and its
unordered pairs. The order by inclusion among these faces is
the subset order, and intersection corresponds to intersection.
\end{corollary}
\begin{proof}
Any such isomorphism arises from an induced embedding and the
image uses exactly the stated indices. Conversely the embedding
of an induced subgraph gives that face. The selected vertex
paths recover $S$, so distinct subsets give distinct faces.
Taking intersections of coordinate faces retains precisely the
common frame, vertex paths and pair paths.
\end{proof}

\begin{corollary}
The number of projective maps of $Q_F$ onto faces of $Q_G$ is
\[
 |\Aut F|\cdot
 \#\{S\subseteq V(G):G[S]\simeq F\}.
\]
The same formula holds for face-lattice maps, affine maps and
isometries onto faces. The full projective permutation group of
$Q_G$ is isomorphic to $\Aut G$, with trivial projective kernel.
\end{corollary}
\begin{proof}
Over a fixed subset giving the correct graph type there are
exactly $|\Aut F|$ graph isomorphisms onto the induced subgraph.
Use Theorem~\ref{front:graph} and its uniqueness statement.
For isomorphisms onto the whole target one uses $S=V(G)$.
\end{proof}

In ordinary categorical language the assignment $G\mapsto Q_G$
is full and faithful with the indicated choices of morphisms.
The empty graph corresponds to the frame polytope. Thus the common
intersection of all image faces is a positive-dimensional face.
For the subset order here, union of subsets need not be the
join taken in the whole face lattice. For example, two different
singleton subsets give faces whose smallest common coordinate
face omits the interior of the path between their midpoints,
whereas the face for their two-element union includes that path.

\section{Separating a prescribed field from the graph maps}\label{sec:combine}

\subsection{A join with no exchange of factors}

We finish by combining the two realization problems. Fix a field
$K\ne\Q$ as in Theorem~\ref{front:cost}. Let $C_*$ be any
rational cone with full field $K$, every connected component
of which has nonrational full field. For example one can take
a connected model, or a model attaining both unrestricted minima.
Write $c$ for its number of components, $d_*$ for its rank,
$v_*$ for its ray count and $\Pi_*=\Pi(C_*)$.
Choose once a rational strictly positive form $\ell_*$ on this
cone. Let $C_G$ denote the homogenization cone of the unmarked
polytope $Q_G$ of Section~\ref{sec:frame}, with height $\ell_G$.
Define a rational polytope
\[
 J_G=(C_*\oplus C_G)\cap\{(u,v):\ell_*(u)+\ell_G(v)=1\}.
\]
The two sets of extreme rays are disjoint and the ranks add.
Neither the choice of $\ell_*$ nor an identification of the
vertices with the factors is added as a mark.

\begin{theorem}\label{thm:join}
For finite simple graphs $F,G$, the following assertions hold.
\begin{enumerate}
\item The field of $J_G$ is $K$, and its projective permutation
group is $\Pi_*\times\Aut G$. Its rank and vertex count exceed
those of $Q_G$ by $d_*$ and $v_*$ respectively.
\item Projective isomorphisms of $J_F$ onto faces of $J_G$,
identified when they have the same vertex map, are naturally
in bijection with
\[
 \Pi_*\times\emb_{\rm ind}(F,G).
\]
The image face is the join of the entire fixed factor with a
face from Corollary~\ref{cor:copies}. Under composition the
first components multiply and the second compose.
\item For each vertex map the geometric projectivities inducing
it are parametrized, after one choice of lift, by $(\rp)^c$.
Each vertex map has a rational positive lift. A choice of
positive linear lifts over $F_0\subseteq\R$ compatible with
all compositions exists exactly when $K\subseteq F_0$.
\end{enumerate}
\end{theorem}

\begin{proof}
The cone $C_G$ is connected by Proposition~\ref{prop:fib} and
\eqref{supports}, because $D_G$ has no isolated vertices.
Its field is rational. It cannot be exchanged with a component
of $C_*$ by a real cone isomorphism. Indeed a permutation
realizable between two rational cones is realizable by a rational
map by Lemma~\ref{lem:rat}, and rationally isomorphic cones have
the same field. It follows that the permutation group splits
as asserted, by extending the actions on the two summands.
The field formula follows from Theorem~\ref{thm:sum}.

A face of the direct sum cone is a direct sum of faces. To see
this, decompose a supporting form as a sum of forms on the
summands. Each is nonnegative on its own cone, so vanishing
of the sum requires vanishing of both terms. Thus a projective
map to a face lifts to a cone isomorphism
\begin{equation}\label{joinface}
 C_*\oplus C_F\longrightarrow D_*\oplus D_G',
\end{equation}
where $D_*$ is a face of $C_*$ and $D_G'$ a face of $C_G$.

Every component of $D_G'$ has rational full field. If $D_G'$
is nonzero, its section is a face of a rational two-level
polytope, so has rational field by Section~\ref{sec:binary}.
The compositum formula then gives the same conclusion on
each component. If it is zero, it has no components. From
Lemma~\ref{lem:component} each nonrational component on the
left of \eqref{joinface} must consequently be sent to a
component of $D_*$. Their ranks already add to $d_*$. It
follows that $D_*$ has rank $d_*$ and equals $C_*$.
All of its components have been used, so $C_F$ is mapped
onto $D_G'$. Theorem~\ref{front:graph} now gives the graph
embedding. Conversely taking direct sums of a lift on $C_*$
and an inclusion on the graph factor gives every indicated
vertex map. This description also proves the composition rule.

By comparing two maps with the same vertex map on the common
image span, the difference in cone lifts is given by the $c+1$
independent component scalars on the source. Projectivization
removes one common scalar, leaving $c$ positive parameters. For
individual rational lifts use Lemma~\ref{lem:rat}. For compatible
linear lifts the automorphisms of one object already force the
field to contain $K$. Conversely use a group section over $K$
for $C_*$ and the coordinate inclusions in homogeneous coordinates
for the graph embeddings. Their direct sums compose as required.
\end{proof}

\begin{corollary}\label{cor:arbg}
Let $K$ be generated by radicals with $[K:\Q]\ge3$, and let $U$
be any finite group. There is a rational polytope whose full
projective permutation group is $\A(K)\times U$ and whose
least field is $K$. A subgroup of the second factor alone
admits a rational chart. A subgroup of the first factor has
field degree equal to its order.
\end{corollary}

\begin{proof}
Use the connected model of Theorem~\ref{thm:model} for $K$ and
a graph with automorphism group $U$ by Frucht's theorem
\cite{Frucht}. For the last assertions restrict to the components
in Theorem~\ref{thm:sum} and use the injectivity of the determinant
class homomorphism on the first factor.
\end{proof}

There is a stronger version of the cost statement for this
construction. The source and target graphs can be arbitrarily
large while the least field remains fixed. If minimum extra rank
and minimum extra ray count are desired among constructions that
adjoin a fixed direct summand, take the simultaneous optimum of
Theorem~\ref{front:cost}. Conversely if the same arithmetic field
is obtained by adjoining any rational cone as a fixed direct
summand to $C_G$, that summand must itself have field $K$ by
Theorem~\ref{thm:sum}. The costs in \eqref{introd} and
\eqref{introv} are therefore exact in this class of constructions.

\subsection{Examples and distinctions}

Let $K=\Q(\sqrt[3]{2})$. The fixed connected model has rank three
and six rays. Join its rational section to $Q_G$. Even if $G$
is rigid, the resulting polytope has three distinct projective
vertex permutations. Each has a rational representative. To
realize all three affinely at once one must adjoin $\sqrt[3]{2}$.
For any $F$ the number of vertex maps onto faces of this joined
target is
\[
 3\,|\Aut F|\cdot \#\{S\subseteq V(G):G[S]\simeq F\}.
\]
There are infinitely many geometric projectivities per vertex map,
since the two components can be scaled relatively. Restricting to
the graph factor removes that continuous freedom, and the same
vertex map there is realized by a unique isometry.

As another example take the degree-eight multiquadratic field
from Section~\ref{sec:cost}. Its minimum model uses two components
of field degrees four and two. The connected realization uses
one component. The two options have the same rank and the same
least field. The former saves two vertices and introduces one
additional continuous parameter in each projective fibre of the
join. Thus the field by itself does not determine the size of
these fibres.

\subsection{Further questions}

The constructions leave several precise extremal problems. The
minimum rank and the minimum vertex count are attained together.
Polarity gives the corresponding pair involving the number of
facets. It would be useful to determine, for a given field,
the possible pairs of vertex and facet counts at minimum rank.
Already for a connected cone whose field degree equals the rank,
both counts are multiples of the rank, and the group is regular
on each orbit. The orbit divisibilities of
Theorem~\ref{thm:orbit} apply simultaneously to all the intermediate
faces.

The marked construction uses a number of coordinates linear in
the vertices and a vertex list linear in the vertices and edges.
For unmarked face maps, the paths for nonedges in
Section~\ref{sec:frame} are responsible for a quadratic cost on
sparse graphs. Can one retain a linear bound in the unmarked
case, while keeping the two-level condition and uniqueness for
each induced embedding? The origin criterion in
Theorem~\ref{thm:apex} separates this question from the problem
of recognizing maps of the auxiliary graphs.

Finally, Theorem~\ref{thm:join} enforces separation by direct
summands. A different realization problem asks for connected
cones with a specified nonrational field, a specified kernel of
the determinant class map, and prescribed maps to proper faces.
At degree equal to rank the kernel must be trivial. More generally
the fixed space identity \eqref{fixed} constrains the multiplicity
of the trivial representation of that kernel. These restrictions
suggest studying the rank needed to impose a given kernel along
with the field.

\end{document}